\documentclass[11pt]{amsart}
\usepackage{amssymb,amsmath,booktabs}
\usepackage{array}
\usepackage{float}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{tikz}
\usetikzlibrary{calc,shapes.geometric}

\definecolor{unknownK}{gray}{0.90}
\definecolor{priorK}{RGB}{212,228,244}
\definecolor{ruledBefore}{RGB}{236,170,166}
\definecolor{ruledNow}{RGB}{194,44,40}
\definecolor{holdsK}{RGB}{32,215,72}

\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}
\usepackage[all]{hypcap}
\hypersetup{pdftitle={Lower Bounds for Algebraic, Space-Bounded, and Semidefinite Proof Systems},pdfauthor={Dave Goel}}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\E}{\mathbb{E}}

\newcommand{\one}{\mathbf{1}}
\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\Sym}{\mathrm{Sym}}
\newcommand{\Unif}{\mathrm{Unif}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dom}{\operatorname{dom}}
\newcommand{\blk}{\operatorname{blk}}
\newcommand{\Sat}{\operatorname{Sat}}
\newcommand{\PC}{\mathrm{PC}}
\newcommand{\NCPC}{\mathrm{NC\text{-}PC}}
\newcommand{\NCNS}{\mathrm{NC\text{-}NS}}
\newcommand{\SoS}{\mathrm{SoS}}
\newcommand{\NCSoS}{\mathrm{NC\text{-}SoS}}
\newcommand{\GIP}{\mathrm{GIP}}
\newcommand{\IP}{\mathrm{IP}}
\newcommand{\LTF}{\mathrm{LTF}}
\newcommand{\Tseitin}{\mathrm{Tseitin}}
\newcommand{\MaxCut}{\mathrm{MaxCut}}

\newcommand{\paperversion}{3.10}
\newcommand{\paperdate}{December 1, 2026}
\newcommand{\paperfirstdate}{November 30, 2026}

\title[Lower Bounds for Algebraic, Space-Bounded, and Semidefinite Proofs]{Lower Bounds for Algebraic, Space-Bounded, and Semidefinite Proof Systems}
\author{Dave Goel}

\gdef\fnone{\raggedright Expanded version, with further results~\cite{GoelExpanded}: \url{https://hexagonmath.org/2611.01491}\spacefactor=3000 }
\gdef\fntwo{\raggedright Theorems~\ref{thm:nc-pc-ns}--\ref{thm:ncsos-phases} are proved in Lean~4 from Lean's three standard axioms alone, and checked with lake comparator using nanoda 0.4.32: \url{https://github.com/david44hello/paper_proof-complexity-lower-bounds/tree/v3.10/lean}\spacefactor=3000 }

\skip\footins=7pt plus 11pt minus 3pt

\begin{document}

\maketitle\footnotetext[1]{\fnone}\footnotetext[2]{\fntwo}
\vspace{-12pt}

\begin{center}
\footnotesize First version: \paperfirstdate. This version (\paperversion): \paperdate.
\end{center}

\begin{abstract}
We prove four lower-bound theorems on the limits of algebraic, space-bounded, and semidefinite proof systems. A proof system is a fixed set of rules for proving that equations have no solution or that an inequality holds; a lower bound shows that, under those rules, every proof of certain hard instances must use many terms, large working memory, or high polynomial degree. First, for all integers $k \ge 2$ and $n \ge 1$ and every nonzero associative ring with~$1$, a system of $n + 2$ equations in $n + k + 1$ non-commuting variables has a step-by-step refutation (dynamic left polynomial calculus) of degree~$2$ with $O(k^2 n)$ monomials, while every one-shot refutation (static two-sided Nullstellensatz) needs at least $k^n$ written-out monomials. Over every field, we also separate these systems from their commutative and one-sided versions. Second, we study semantic proofs whose lines combine either group-product gates or real halfspaces and modular congruences. A group-product gate tests whether a fixed-length product of multiparty (number-on-forehead) group-valued functions---each omitting one input block---lands in a small accepted set, over finite groups of bounded irreducible representation dimension or (finite or infinite) groups with a normal abelian subgroup of bounded index. On lifted formulas (each variable replaced by a block of new variables), we prove trade-offs between proof memory and the number of times input clauses are loaded; in the group cases, decision diagrams (querying one gate per node) of any size need depth proportional to the block length.

Third, on the standard $n$-simplex $\Delta_n$ ($n \ge 2$), a short elementary proof shows that certifying $x_1 x_2 + \varepsilon$ positive needs Putinar degree above $\frac{1}{8}\varepsilon^{-1/4}$ for $0 < \varepsilon \le 1$ (no certificate exists at $\varepsilon = 0$), although Schm\"udgen, Krivine, and Stengle certificates have degree~$2$; moreover, on a product of $M$ copies of any compact spectrahedron with at least two points, we construct matrix inequalities whose Putinar and Schm\"udgen certificates need degree linear in~$M$. Fourth, for two infinite families of XOR Bell inequalities we determine, for every proposed upper bound $\gamma$ on the two-party game score, whether a commutative (classical) and a non-commutative (quantum) sum-of-squares certificate exist, and their exact smallest degrees.\footnotemark[1] These results are verified in Lean.\footnotemark[2]
\end{abstract}

\section{Introduction}\label{sec:intro}

Since Cook and Reckhow~\cite{CR79} formulated propositional proof complexity as the structural program for separating $\mathsf{NP}$ from $\mathsf{coNP}$, the field has charted a rich hierarchy of algebraic, space-bounded, and semialgebraic proof systems---surveyed in the monographs and overviews of Kraj\'{i}\v{c}ek~\cite{Kra19}, Razborov~\cite{Raz16}, Nordstr\"om~\cite{Nor13}, and Fleming, Kothari, and Pitassi~\cite{FKP19}. These systems model reasoning in automated satisfiability (SAT) solving, polynomial-ideal refutations, robust semidefinite optimization, and quantum nonlocality. While superpolynomial lower bounds for unrestricted Frege systems (propositional proof systems manipulating general formulas) remain open, this paper establishes four lower-bound theorems in four active areas:

\begin{figure}[p]
\centering
\begin{tikzpicture}[
  font=\scriptsize,
  box/.style={draw=black!75, rounded corners=2pt, line width=0.55pt, align=left, inner sep=2.2pt, anchor=north west},
  hdr/.style={font=\footnotesize\bfseries, anchor=north west, inner sep=0pt},
  lbl/.style={font=\scriptsize\bfseries, anchor=east, align=right}
]

\node[hdr] (ha) at (0, 0.00) {(a) Proofs with non-commuting variables (Theorem~\ref{thm:nc-pc-ns})};
\node[box, fill=priorK, text width=13.25cm] (a1) at ([xshift=2.45cm, yshift=-3.2pt]ha.south west) {Lower bounds for non-commutative computation~\cite{Nis91}; a characterization of Frege proofs by non-commutative formulas~\cite{LTW18}; for commuting variables, degree gaps between one-shot (Nullstellensatz) and step-by-step (polynomial calculus) proofs~\cite{Kra19}.};
\node[lbl] at (2.28,0 |- a1.center) {Known\\before};
\node[box, fill=unknownK, text width=13.25cm] (a2) at ([yshift=-2.4pt]a1.south west) {An exponential monomial-size gap between one-shot two-sided and step-by-step proofs over every nonzero ring; exact degree-preserving commutator simulation with explicit monomial-sum overhead.};
\node[lbl] at (2.28,0 |- a2.center) {Not known\\before};
\node[box, fill=holdsK!75, text width=13.25cm] (a3) at ([yshift=-2.4pt]a2.south west) {\textbf{Step by step:} degree~$2$ and $O(k^2 n)$ monomials.\; \textbf{One shot (two-sided):} at least $k^n$ written-out monomials over every nonzero unital ring.\; \textbf{Also:} over every field (including characteristic~$2$), refuting the commutative equations need not refute the non-commutative ones; left, right, and two-sided proofs separate cleanly.};
\node[lbl] at (2.28,0 |- a3.center) {Proved\\here};

\node[hdr] (hb) at ([xshift=-2.45cm, yshift=-7.5pt]a3.south west) {(b) Memory for strong-line proofs on lifted expander Tseitin with long blocks (Theorem~\ref{thm:frege-space})};
\node[box, fill=priorK, text width=13.25cm] (b1) at ([xshift=2.45cm, yshift=-3.2pt]hb.south west) {Cutting planes: space bounds with bounded weights; with unbounded weights, $5$ lines suffice~\cite{GPT15}. General length--memory lower bounds for low-communication proofs~\cite{HN12,GooP18}.};
\node[lbl] at (2.28,0 |- b1.center) {Known\\before};
\node[box, fill=unknownK, text width=13.25cm] (b2) at ([yshift=-2.4pt]b1.south west) {Group-product proof lines (fixed $r_0, D, \tau$, groups in $\mathcal{G}_D$): memory and decision-diagram depth bounds independent of group size. Mixed real-halfspace and congruence lines: explicit load-count trade-offs.};
\node[lbl] at (2.28,0 |- b2.center) {Not known\\before};
\node[box, fill=holdsK!75, text width=6.46cm, minimum height=1.36cm] (b3l) at ([yshift=-2.4pt]b2.south west) {\textbf{Result 1 (group-product gates):}\\For fixed $r_0, D, \tau$ and at most $2^N$ axiom loads, memory needs $\Omega(N)$ axioms or $\Omega(N)$ gates; any decision diagram needs depth $\Omega(K)$ (independent of group size).};
\node[box, fill=holdsK!75, text width=6.46cm, minimum height=1.36cm] (b3r) at ([xshift=6.79cm]b3l.north west) {\textbf{Result 2 (halfspaces + congruences):}\\With polynomially many axiom loads, $o(N)$ axioms, and $o(N\log N)$ polynomial-modulus congruences in memory, a proof must hold $\Omega(N)$ halfspaces.};
\node[lbl] at (2.28,0 |- b3l.center) {Proved\\here};

\node[hdr] (hc) at ([xshift=-2.45cm, yshift=-7.5pt]b3l.south west) {(c) Degree of polynomial and matrix positivity certificates (Theorem~\ref{thm:matrix-putinar})};
\node[box, fill=priorK, text width=13.25cm] (c1) at ([xshift=2.45cm, yshift=-3.2pt]hc.south west) {Matrix Putinar existence~\cite{SH06} and fixed-constraint polynomial degree upper bounds~\cite{Hua25}; on the cube, a polynomial of Schm\"udgen degree~$4$ needs Putinar degree $\Omega(\varepsilon^{-1/8})$~\cite{BS24}, improved to $\Omega(\varepsilon^{-1/4})$~\cite[Thm.~2.12]{TB26}; worst-case degree rate $\Theta(\varepsilon^{-1/4})$ under a boundary regularity condition (LICQ)~\cite{TB26}.};
\node[lbl] at (2.28,0 |- c1.center) {Known\\before};
\node[box, fill=unknownK, text width=13.25cm] (c2) at ([yshift=-2.4pt]c1.south west) {The same $\Omega(\varepsilon^{-1/4})$ Putinar-vs.-Schm\"udgen gap on the simplex (known on the cube~\cite{TB26}, conjectured for any two transversal Archimedean constraints~\cite[Rem.~2.13]{TB26}), with an explicit constant and short elementary proof; linear-degree lower bounds for matrix certificates on product sets.};
\node[lbl] at (2.28,0 |- c2.center) {Not known\\before};
\node[box, fill=holdsK!75, text width=6.46cm, minimum height=1.22cm] (c3l) at ([yshift=-2.4pt]c2.south west) {\textbf{Result 1 (simplex, $x_1 x_2 + \varepsilon$):}\\Krivine, Schm\"udgen, and Stengle have degree~$2$; Putinar needs degree $> \varepsilon^{-1/4}/8$ (for $0 < \varepsilon \le 1$) and no certificate exists at $\varepsilon = 0$.};
\node[box, fill=holdsK!75, text width=6.46cm, minimum height=1.22cm] (c3r) at ([xshift=6.79cm]c3l.north west) {\textbf{Result 2 ($m\times m$ matrix certificates):}\\Degree $\Omega(M)$ for Matrix-Putinar and Full Schm\"udgen on $M$ copies of any compact $\ge 2$-point spectrahedron (control, graph theory).};
\node[lbl] at (2.28,0 |- c3l.center) {Proved\\here};

\node[hdr] (hd) at ([xshift=-2.45cm, yshift=-7.5pt]c3l.south west) {(d) Classical versus quantum sum-of-squares certificates for Bell inequalities (Theorem~\ref{thm:ncsos-phases})};
\node[box, fill=priorK, text width=13.25cm] (d1) at ([xshift=2.45cm, yshift=-3.2pt]hd.south west) {For XOR games, degree-$2$ quantum sum-of-squares certificates are exact at the quantum maximum $\beta_Q$~\cite{Tsi87,Weh06,PNA10}; exact classical degrees for knapsack and odd-clique constraints~\cite{Gri01b,Lau03,FSP16}.};
\node[lbl] at (2.28,0 |- d1.center) {Known\\before};
\node[box, fill=unknownK, text width=13.25cm] (d2) at ([yshift=-2.4pt]d1.south west) {A connected infinite Bell family classifying every bound $\gamma$ with a growing additive quantum--classical gap (the relative gap tends to~$0$), or a single family stepping through four exact degree regimes.};
\node[lbl] at (2.28,0 |- d2.center) {Not known\\before};
\node[box, fill=holdsK!75, text width=6.46cm, minimum height=1.22cm] (d3l) at ([yshift=-2.4pt]d2.south west) {\textbf{Result 1 (odd cycle $\times$ hypercube):}\\Gap $\beta_Q - \beta_C \ge 2^d$. Below $\beta_C$: no certificate. For $\beta_C \le \gamma < \beta_Q$: no quantum proof, classical degree~$4$. For $\gamma \ge \beta_Q$: both degree~$2$.};
\node[box, fill=holdsK!75, text width=6.46cm, minimum height=1.22cm] (d3r) at ([xshift=6.79cm]d3l.north west) {\textbf{Result 2 (odd cycle $\times$ odd clique, $2s+1$):}\\Four exact regimes as $\gamma$ grows: none, then classical degree $2s+2$, then $4$, then $2$ (no quantum proof for $\gamma < \beta_Q$; both degree~$2$ for $\gamma \ge \beta_Q$).};
\node[lbl] at (2.28,0 |- d3l.center) {Proved\\here};
\end{tikzpicture}
\caption{\textbf{Before and after this paper in four active proof-complexity areas.} Each panel reads top to bottom: \emph{Known before} (light blue), \emph{Not known before, to our knowledge} (gray), and \emph{Proved here} (green, Theorems~\ref{thm:nc-pc-ns}--\ref{thm:ncsos-phases}). In Panel~(a), $k \ge 2$ is the number of letters and $n \ge 1$ is the number of steps of the equation family. In Panel~(b), $N$ is the number of base variables before lifting (the lifted formula has $\Theta(N^2)$ variables or more), $K$ is the block length, $r_0$ is the number of factors in a gate, $\tau$ is the number of accepted values, and $\mathcal{G}_D$ is the class of groups of Theorem~\ref{thm:frege-space} (finite groups with irreducible representations of dimension at most $D$, or finite or infinite groups with a normal abelian subgroup of index at most $D$). In Panel~(d), $d$ is the dimension of the hypercube, $\gamma$ is the proposed upper bound on the game score, and $\beta_C, \beta_Q$ are the classical and quantum maxima.}
\label{fig:before-after}
\end{figure}

\begin{enumerate}
  \item \emph{Free-variable non-commutative algebraic proof systems.} We compare two ways to certify that polynomial equations in non-commuting variables have no solution: building the contradiction step by step, or writing it down all at once. Non-commutative algebraic computation has been studied since Nisan~\cite{Nis91}, and Li, Tzameret, and Wang~\cite{LTW18} characterized propositional proofs via non-commutative formulas over fields. To our knowledge, no prior result established an exact exponential separation ($\ge k^n$ versus $O(k^2 n)$ written-out monomials) between static two-sided non-commutative Nullstellensatz ($\NCNS^{\text{2-sided}}$) and dynamic left polynomial calculus ($\NCPC^{\mathrm{left}}$) uniformly across every nonzero unital associative ring~$R$. Over every field $\F$ (including $\operatorname{char}\F = 2$), we also exhibit a system that the commutative rules refute although it has a solution in $2 \times 2$ matrices over the algebraic closure $\overline{\F}$ (so no non-commutative refutation exists), prove exact degree-preserving commutator simulation with explicit monomial-sum overhead, and establish exact one-sided versus two-sided degree dichotomies. (The exponential bound counts written-out monomials; as an algebraic formula, the static multiplier has size $O(kn)$, Remark~\ref{rem:nc-formula-size}.)
  \item \emph{Proof space for rich-gate semantic Frege systems.} Here a proof holds formulas in a working memory; at each step it may load (download) an input axiom, draw a sound logical conclusion, or erase, and we ask how much memory it needs. Proof space was introduced and developed in~\cite{ET01,AD08,BN08,BN11,Nor13}. Galesi, Pudl\'ak, and Thapen~\cite{GPT15} proved super-constant space lower bounds for bounded-weight cutting planes alongside a constant space-$5$ upper bound for unbounded-weight cutting planes (ruling out pure space lower bounds without a length or load bound). Huynh and Nordstr\"om~\cite{HN12} and G\"o\"os and Pitassi~\cite{GooP18} proved length--space lower bounds for semantic cutting planes with unbounded weights and for other proof systems whose lines have low randomized communication cost. To our knowledge, no prior work established group-order-independent space--download trade-offs or arbitrary-size decision-DAG depth bounds for semantic Frege systems using fixed-target-count ($\tau$) group-product gates over finite non-abelian groups of bounded irreducible representation dimension or infinite virtually-abelian groups of bounded index. We also prove an explicit closed-form download-count trade-off (allowing unlimited zero-download internal inferences) for lines mixing unbounded-real-weight halfspaces with polynomial-modulus congruences on lifted expander Tseitin axioms, which polynomial calculus over $\F_2$ ($\PC/\F_2$) refutes in constant line space. Here $N$ counts the variables of the base formula before lifting; the lifted formula has $\Theta(N^2)$ variables in the group case (and $\Theta(N^2(\log N)^2)$ with halfspaces).
  \item \emph{Quantitative Archimedean Putinar rates and matrix Positivstellensatz lower bounds.} A Positivstellensatz certificate proves that a polynomial is positive on a set by writing it through sums of squares and the defining constraints, and we ask how large its degree must be. Schm\"udgen~\cite{Sch91} proved that positivity certificates exist on every compact semialgebraic set, Putinar~\cite{Put93} strengthened the representation under the Archimedean quadratic-module condition, and Scherer and Hol~\cite{SH06} extended Putinar's theorem to $m \times m$ matrix-valued polynomials governing robust semidefinite programs (SDPs) in control theory~\cite{BEFB94} (with polynomial degree upper bounds for fixed Archimedean polynomial matrix constraints proved by Huang~\cite{Hua25}). Baldi and Slot~\cite{BS24} proved that $(1-x_1^2)(1-x_2^2) + \varepsilon$, which has a Schm\"udgen certificate of degree~$4$, needs Putinar degree $\Omega(\varepsilon^{-1/8})$ on the hypercube. Taveira Blomenhofer et al.~\cite{TB26} raised this hypercube separation to the optimal $\Omega(\varepsilon^{-1/4})$~\cite[Theorem~2.12]{TB26} and proved the $\Theta(1/k^4)$ worst-case error rate at certificate degree~$k$ under the linear independence constraint qualification (LICQ: active constraint gradients are linearly independent at every boundary point; see also Tran and Toh~\cite{TT26}). They also record a conjecture of Baldi and Ko\v{c}vara that $g_1 g_2 + \varepsilon$ behaves the same way for any two constraints meeting transversally whose quadratic module is Archimedean~\cite[Remark~2.13]{TB26}. We prove the same $\Omega(\varepsilon^{-1/4})$ gap on the simplex $\Delta_n$, for $x_1 x_2 + \varepsilon$, with the explicit bound: Putinar degree above $\frac{1}{8}\varepsilon^{-1/4}$ for all $0 < \varepsilon \le 1$ (no certificate at $\varepsilon = 0$) and a short elementary proof; there Schm\"udgen, Krivine, and Stengle certificates all have degree~$2$. We also give a unified degree-$1$ matrix square-root change of variables (pullback) that transfers Grigoriev's expander Tseitin bound~\cite{Gri01a} to linear $\Omega(M)$ degree lower bounds for $m \times m$ Matrix-Putinar and Full Matrix-Schm\"udgen certificates on $M$-fold products $\mathcal{X}^M$ of compact spectrahedra (illustrated on Kalman--Yakubovich--Popov, discrete-time linear-quadratic regulator Riccati, and Fiedler spectrahedra).
  \item \emph{Complete non-commutative versus commutative sum-of-squares ($\SoS$) phase diagrams.} A Bell inequality bounds the score of a two-party game: classical players reach at most $\beta_C$ and quantum players reach at most $\beta_Q$, and we ask which proposed bounds $\gamma$ admit a sum-of-squares proof with commuting variables and with non-commuting variables. By Tsirelson's theorem for bipartite XOR games~\cite{Tsi87,Weh06} and the non-commutative sum-of-squares ($\NCSoS$ / Navascu\'es--Pironio--Ac\'in, NPA) hierarchy of Pironio, Navascu\'es, and Ac\'in~\cite{PNA10}, degree-$2$ $\NCSoS_2$ is exact at the quantum maximum $\beta_Q$ of any bipartite XOR Bell operator, while Grigoriev~\cite{Gri01b}, Laurent~\cite{Lau03}, and Fawzi, Saunderson, and Parrilo~\cite{FSP16} pinned down exact commutative $\SoS$ degrees for knapsack and odd-clique constraints (see also Kunisky and Yu~\cite{KY26} for linear-algebraic $\SoS$ degrees). To our knowledge, no prior construction gave connected infinite XOR Bell families on $n = 2^d(2m+1)$ vertices (a cycle of length $2m+1$ times a $d$-dimensional hypercube) classifying every threshold $\gamma$ with additive gap $\beta_Q - \beta_C \ge 2^d = \Theta(n/m)$ at exact commutative degree~$4$ (the relative gap tends to~$0$). Likewise, no prior construction gave a single family (odd cycle times odd clique on $2s+1$ vertices) stepping through four exact regimes with commutative $\SoS$ degree $2s+2 \to 4 \to 2$.
\end{enumerate}

Figure~\ref{fig:before-after} summarizes the before-and-after advances in all four areas. Sections~\ref{sec:nc-pc-ns}--\ref{sec:ncsos} are modular and independently readable; all proofs are self-contained modulo classical approximation inequalities~\cite{Mar89,Ber12,Riv90}, standard representation theory, discrepancy, and expander-Tseitin width bounds~\cite{Ser77,CG88,BNS92,Nis93,BW01,AD08}, and the sum-of-squares degree bounds of Grigoriev~\cite{Gri01b}, Laurent~\cite{Lau03}, and Fawzi, Saunderson, and Parrilo~\cite{FSP16}. Natural open boundaries at each theorem are discussed in Section~\ref{sec:discussion}.

\subsection{Notation Overview and Statements of the Main Results}\label{subsec:main-theorems}

These symbols are needed only for the formal statements below (each is defined in full at the start of Sections~\ref{sec:nc-pc-ns}--\ref{sec:ncsos}):
\begin{itemize}
  \item \emph{Section~\ref{sec:nc-pc-ns}:} $R\langle X\rangle$ is the free associative algebra over a nonzero unital associative ring $R$; $\NCPC^{\mathrm{left/right/2\text{-}sided}}$ denotes dynamic polynomial calculus with left, right, or two-sided variable multiplication; $\NCNS^{\mathrm{left/2\text{-}sided}}$ denotes static Nullstellensatz certificates; $\mathcal{F}_{\mathrm{comm}}$ is the image of $\mathcal{F}$ under abelianization; and $|p|_{\mathrm{mon}}$ counts nonzero monomials in $p$.
  \item \emph{Section~\ref{sec:frege-space} (lifted formulas):} $F$ is an unsatisfiable $w_0$-CNF (conjunctive normal form with at most $w_0$ literals per clause) on $N$ base variables admitting an Atserias--Dalmau $D_{\mathrm{AD}}$-extendable partial-assignment family~\cite{AD08}. In a lifted formula $F \circ g$, each base variable of $F$ is replaced by a gadget $g$ on a fresh block of bits, and each base clause $C \in F$ is downloadable as \emph{one semantic block-axiom} $C \circ g$; specifically, $\GIP_{r_0,K}(\mathbf{y}) := \bigoplus_{j=1}^K \prod_{a=1}^{r_0} y_j^{(a)}$ is the $r_0$-party generalized inner product on $r_0 K$ bits, $\IP_K := \GIP_{2,K}$ is the $2$-party inner product, $\Tseitin_2$ is the unsatisfiable mod-$2$ vertex-parity formula of a simple $3$-regular expander graph with odd total charge, and $\PC/\F_2$ is ordinary polynomial calculus over the two-element field $\F_2$ (in $\Tseitin_2 \circ g$, the $4$ clauses of each vertex can also be bundled into one algebraic vertex-parity axiom; see Section~\ref{sec:frege-space}).
  \item \emph{Section~\ref{sec:frege-space} (space and gates):} A full-erasure non-monotone semantic Frege refutation tracks total axiom downloads $T_{\mathrm{dl}}$, peak live input axioms $s_{\mathrm{ax}}$, and peak distinct live gates $S_{\mathrm{grp}}$ (or $S_{\LTF}, S_{\mathrm{lin}}$) over $\mathrm{GrpProd}_{r_0}^{(\tau)}/G$ ($r_0$-party $\tau$-target group-product gates), $\LTF_{W=\infty}$ (unbounded-real-weight halfspaces), and $\mathrm{lin}_{\Z_q}$ (mod-$q$ linear congruences).
  \item \emph{Section~\ref{sec:matrix-putinar}:} $\Delta_n$ is the $n$-simplex; $D_{\mathrm{Put}}$, $D_{\mathrm{Schm}}$, $D_{\mathrm{Kriv}}$, and $D_{\mathrm{Sten}}$ are the minimum Putinar, Schm\"udgen, Krivine--Handelman, and unit-denominator Stengle certificate degrees; for a compact spectrahedron $\mathcal{X} = \{X : G_a(X) \succeq 0\}$, $t_{\mathcal{X}} : \mathcal{X} \to [-1,1]$ denotes an affine-linear scalar readout attaining both $\pm 1$ on $\mathcal{X}$ (for the Riccati spectrahedron below, $P_* \succ 0$ is a symmetric positive-definite fixed point of the algebraic Riccati operator).
  \item \emph{Section~\ref{sec:ncsos}:} For a graph $H$ with Laplacian $L(H)$ and Cartesian product $\square$, $\mathcal{B}_{L(H)} = \mathbf{A}^\top L(H)\mathbf{B}$ is the bipartite XOR Bell operator modulo $\mathcal{I}_{\mathrm{Bell},n} := \langle A_u^2 - 1,\, B_v^2 - 1,\, [A_u, B_v]\rangle$, with classical maximum $\beta_C$, quantum maximum $\beta_Q$, and minimum even non-commutative/commutative $\SoS$ degrees $d_{\NCSoS}(\gamma), d_{\SoS}(\gamma)$ certifying $\gamma I - \mathcal{B}_{L(H)} \ge 0$ (abbreviated below as $\NCSoS = d$ and $\SoS = d$); $|\Phi^+\rangle := \frac{|00\rangle+|11\rangle}{\sqrt{2}}$ is the maximally entangled two-qubit state.
\end{itemize}

\noindent\emph{In words (Theorem~\ref{thm:nc-pc-ns}):} With non-commuting variables, a step-by-step proof can be exponentially shorter (counted in written-out monomials) than every one-shot proof over any nonzero ring, and refuting the commuting version of a system need not refute the non-commuting one.

\begin{theorem}[Non-Commutative Polynomial-Calculus and Nullstellensatz Separations]\label{thm:nc-pc-ns}
Work in the free associative algebra over a field $\F$ or a nonzero unital associative ring $R$ ($1_R \neq 0_R$).
\begin{enumerate}
  \item[\textup{(1)}] \emph{All-field matrix-projector soundness and exact commutator simulation:} Over every field $\F$ (including $\operatorname{char}\F = 2$), the system $\mathcal{F}_{\mathrm{proj}} := \{x^2 - x,\, y^2 - y,\, (xy-yx)z - 1\} \subset \F\langle x,y,z\rangle$ obeys $\deg_{\PC/\F}((\mathcal{F}_{\mathrm{proj}})_{\mathrm{comm}}) = 0$ versus $\deg_{\NCPC^{\text{2-sided}}/\F}(\mathcal{F}_{\mathrm{proj}}) = \infty$. For any $\mathcal{F} \subset \F\langle x_1,\dots,x_n\rangle$ with $\max_{A\in\mathcal{F}}\deg(A) \le \deg_{\PC/\F}(\mathcal{F}_{\mathrm{comm}}) =: D \ge 2$ and $\mathcal{C}_n := \{x_i x_j - x_j x_i : i < j\}$, we have $\deg_{\NCPC^{\text{2-sided}}/\F}(\mathcal{F}\cup\mathcal{C}_n) = D$; moreover, if $\Pi$ is a degree-$D$ $\PC/\F$ refutation of $\mathcal{F}_{\mathrm{comm}}$ with $L_{\mathrm{pc}}$ lines, $S_{\mathrm{occ}}$ total monomial occurrences, and used axioms $\mathcal{F}_{\mathrm{used}} \subseteq \mathcal{F}$ of total non-commutative monomial count $S_{\mathrm{ax}} := \sum_{A\in\mathcal{F}_{\mathrm{used}}}|A|_{\mathrm{mon}}$, then $\NCPC^{\text{2-sided}}/\F$ refutes $\mathcal{F}\cup\mathcal{C}_n$ in exact degree $D$ and total monomial-sum size $O(D^3(S_{\mathrm{occ}} + S_{\mathrm{ax}}) + (S_{\mathrm{occ}} + S_{\mathrm{ax}})\log(S_{\mathrm{occ}} + S_{\mathrm{ax}} + 2) + L_{\mathrm{pc}})$.
  \item[\textup{(2)}] \emph{One-sided vs.\ two-sided and exact degree dichotomies:} Over every field $\F$: on $\{xy - 1,\, y\}$, $\deg_{\NCNS^{\mathrm{left}}} = \deg_{\NCPC^{\mathrm{left}}} = 2$ versus $\deg_{\NCPC^{\mathrm{right}}} = \infty$; on $\{xyz - 1,\, y\}$, $\deg_{\NCNS^{\text{2-sided}}} = \deg_{\NCPC^{\text{2-sided}}} = 3$ versus $\deg_{\NCPC^{\mathrm{left}}} = \deg_{\NCPC^{\mathrm{right}}} = \infty$; and on $\mathcal{F}_d^{(n)} := \{x_0,\, x_1 - x_0^d,\dots, x_n - x_{n-1}^d,\, x_n - 1\}$ ($d \ge 2, n \ge 1$), $\deg_{\NCPC^{\mathrm{left}}} = \deg_{\NCPC^{\text{2-sided}}} = d$ versus $\deg_{\NCNS^{\mathrm{left}}} = \deg_{\NCNS^{\text{2-sided}}} = (d-1)n + 1$.
  \item[\textup{(3)}] \emph{Exact full two-sided $\ge k^n$ monomial-size separation over every nonzero unital associative ring $R$:} For every nonzero unital associative ring $R$, every $k \ge 2$, and every $n \ge 1$, on $\mathcal{F}_{\mathrm{exp},k}^{(n)} := \{x_0,\, x_1 - \sum_{j=1}^k a_j x_0,\dots, x_n - \sum_{j=1}^k a_j x_{n-1},\, x_n - 1_R\} \subset R\langle x_0,\dots,x_n, a_1,\dots,a_k\rangle$: dynamic $\NCPC^{\mathrm{left}}/R$ refutes $\mathcal{F}_{\mathrm{exp},k}^{(n)}$ in exact degree~$2$, $(2k+1)n + 3$ lines, and $O(k^2 n)$ total monomials, whereas every full two-sided $\NCNS^{\text{2-sided}}/R$ refutation $1_R = \sum_{r=1}^{M_0} L_{0,r} x_0 R_{0,r} + \sum_{t=1}^n \sum_r L_{t,r}(x_t - \sum_{j=1}^k a_j x_{t-1})R_{t,r} + \sum_r P_r(x_n - 1_R)Q_r$ has degree $\ge n + 1$ (attained) and satisfies the tight bound
  \[
  \sum_{r=1}^{M_0} |L_{0,r}|_{\mathrm{mon}} \;\ge\; \Bigl|\bigcup_{r=1}^{M_0}\supp(L_{0,r})\Bigr| \;\ge\; k^n.
  \]
\end{enumerate}
\end{theorem}

\noindent\emph{In words (Theorem~\ref{thm:frege-space}):} On lifted formulas (each variable replaced by a block of bits), even proofs using rich group-product, halfspace, or congruence lines need large working memory unless they load input axioms very many times, and group-gate decision diagrams need depth proportional to the block length.

\begin{theorem}[Non-Abelian Group-Product and Unbounded-Weight Threshold Frege Space]\label{thm:frege-space}
Let $F$ be an unsatisfiable $w_0$-CNF ($\bot \notin F$) on $N$ base variables admitting an Atserias--Dalmau $D_{\mathrm{AD}}$-extendable family ($D_{\mathrm{AD}} \ge w_0 \ge 1$), where each base clause $C \in F$ is encoded as one semantic block-axiom (as summarized above, $F \circ g$ replaces each variable of $F$ by $g$ on a fresh block of bits, with $\GIP_{r_0,K}$ and $\IP_K = \GIP_{2,K}$ the generalized and two-party inner products, and $\Tseitin_2$ the unsatisfiable mod-$2$ parity formula of a $3$-regular expander). For $K \ge 1$ and $\delta' \in (0,1)$, set $B_{\mathrm{GT}}(K+1,\delta') := \lceil\log_2(K+2)\rceil(\lceil\log_2(\lceil\log_2(K+2)\rceil/\delta')\rceil + 1) + 1$.
\begin{enumerate}
  \item[\textup{(a)}] \emph{Non-abelian finite and infinite virtually-abelian group-product Frege:} Fix $r_0 = d + 1 \ge 2$, $D \ge 1$, $\tau \ge 1$, and let $\mathcal{G}_D$ consist of all finite groups $G$ with $\max_{\rho \in \widehat{G}}\dim(\rho) \le D$ together with all (finite or infinite) virtually-abelian groups admitting a normal abelian subgroup $A \trianglelefteq G$ of index $[G:A] \le D$. Set $\Lambda := \min(\tau, \sqrt{D\tau}) D^d$ and let $K \ge 2^d$.
  Then every full-erasure non-monotone semantic $\mathrm{Frege}(\bigcup_{G \in \mathcal{G}_D}\mathrm{GrpProd}_{r_0}^{(\tau)}/G)$ refutation of $F \circ \GIP_{r_0,K}$ with download count $T_{\mathrm{dl}}$, peak axiom space $s_{\mathrm{ax}}$, and live gate pool $S_{\mathrm{grp}}$ satisfies either $s_{\mathrm{ax}} w_0 > D_{\mathrm{AD}}$ or $12 w_0 T_{\mathrm{dl}} (2\Lambda + 1)^{S_{\mathrm{grp}}}(1 - 2^{-d})^{K/2^d} \ge 1$; and every mixed-group decision-DAG $\mathrm{GrpProd}_{r_0}^{(\tau)}$ refutation with no restriction on its size has depth $d_{\mathrm{grp}} \ge \frac{K}{4^d \ln(2(\Lambda + 1))}$.
  On $3$-regular expander $\Tseitin_2 \circ \GIP_{r_0,K}$ ($N \ge 6$, encoded by its $|V|$ algebraic vertex-parity axioms of total size $O_d(N^2)$) with linear blocks $K = \lceil 4^{d+1}N\rceil$, any $T_{\mathrm{dl}} \le 2^N$ refutation requires $s_{\mathrm{ax}} = \Omega(N)$ or $S_{\mathrm{grp}} > \frac{3N}{\log_2(2\Lambda+1)}$ (at $D = 1$, this covers all degree-$\le d$ polynomial-equality gates over arbitrary finite and infinite abelian groups), whereas syntactic $\PC/\F_2$ refutes the lifted vertex-parity encoding in degree $d+1$, line space~$3$, and $O_d(N^3)$ total monomial occurrences.
  \item[\textup{(b)}] \emph{Unbounded-real-weight halfspaces plus mixed-modulus congruences:} For every $K \ge 1$ and $Q \ge 2$, every full-erasure non-monotone semantic $\mathrm{Frege}(\LTF_{W=\infty} \cup \bigcup_{q \le Q}\mathrm{lin}_{\Z_q})$ refutation of $F \circ \IP_K$ obeys either $s_{\mathrm{ax}} w_0 > D_{\mathrm{AD}}$ or
  \[
  2 B_{\LTF} + 2 S_{\mathrm{lin}}\lceil\log_2 Q\rceil + 2\log_2(8w_0 T_{\mathrm{dl}}) \;>\; K,
  \]
  where $B_{\LTF} := 0$ if $S_{\LTF} = 0$ and $B_{\LTF} := S_{\LTF} B_{\mathrm{GT}}(K+1, \frac{1}{8w_0 S_{\LTF} T_{\mathrm{dl}}})$ if $S_{\LTF} \ge 1$.
  On $3$-regular expander $\Tseitin_2 \circ \IP_K$ (encoded by its $|V|$ algebraic vertex-parity axioms of total size $O(N^2(\log N)^2)$) with $Q = N^b$ and near-linear $K = C N (\log N)^2$, every polynomial-download refutation requires $s_{\mathrm{ax}} = \Omega(N)$ or $S_{\LTF}(\log N)^2 + S_{\mathrm{lin}}\log N = \Omega(N(\log N)^2)$ (so $S_{\LTF} = \Omega(N)$ when $S_{\mathrm{lin}} = o(N\log N)$), whereas $\PC/\F_2$ refutes the lifted vertex-parity encoding in degree~$2$ and line space~$3$.
\end{enumerate}
\end{theorem}

\noindent\emph{In words (Theorem~\ref{thm:matrix-putinar}):} On the standard simplex, Putinar positivity certificates can need far higher degree than Schm\"udgen, Krivine, and Stengle certificates; and on products of $M$ compact matrix-defined sets, matrix positivity certificates can require degree linear in~$M$.

\begin{theorem}[Scalar LICQ Simplex and Matrix Positivstellensatz Lower Bounds]\label{thm:matrix-putinar}
The following scalar and matrix-valued Positivstellensatz degree lower bounds hold unconditionally.
\begin{enumerate}
  \item[\textup{(a)}] \emph{Archimedean LICQ simplex separation:} For every $n \ge 2$, the Putinar quadratic module $M(\Delta_n)$ of the standard simplex $\Delta_n$ is explicitly Archimedean at degree~$3$ ($n - \|x\|_2^2 \in M_3(\Delta_n)$). For $f_\varepsilon(x) := x_1 x_2 + \varepsilon$, we have $D_{\mathrm{Kriv}}(f_\varepsilon;\Delta_n) = D_{\mathrm{Schm}}(f_\varepsilon;\Delta_n) = D_{\mathrm{Sten}}(f_\varepsilon;\Delta_n) = 2$ for every $\varepsilon \ge 0$, whereas $D_{\mathrm{Put}}(x_1 x_2;\Delta_n) = \infty$ and $D_{\mathrm{Put}}(x_1 x_2 + \varepsilon;\Delta_n) > \frac{1}{8\varepsilon^{1/4}}$ for every $\varepsilon \in (0, 1]$.
  \item[\textup{(b)}] \emph{Linear-degree $m \times m$ Matrix-Putinar and Full Matrix-Schm\"udgen lower bounds:} Let $\mathcal{X}$ be any compact spectrahedron admitting an affine-linear readout $t_{\mathcal{X}} : \mathcal{X} \to [-1,1]$ with feasible endpoints $X^\pm \in \mathcal{X}$ attaining $t_{\mathcal{X}}(X^\pm) = \pm 1$---in particular, the Kalman--Yakubovich--Popov passive-control spectrahedron $\mathcal{K}_{\mathrm{KYP}}(A,B)$ ($d \ge 2, r \ge 1, A + A^\top \preceq -2\alpha I_d, \alpha > 0$, readout $t_{\mathrm{KYP}}(P,C,D) = 2D_{1,1} - 1$), the naturally compact discrete-time LQR algebraic Riccati spectrahedron $\mathcal{R}_{\mathrm{Ric}}(A,B,Q,R_0)$ ($d \ge 2, r \ge 1, \|A\|_2 < 1, Q, R_0 \succ 0$, readout $t_{\mathrm{Ric}}(P) = \frac{2}{\Tr(P_*)}\Tr(P) - 1$), or the Fiedler algebraic-connectivity spectrahedron $\mathcal{F}_{\mathrm{Fied},d}(\mu)$ ($d \ge 3, \mu \in (0, d-2]$, readout $t_{\mathrm{Fied}}(w) = 2w_{1,2} - 1$).
  Let $G_{\mathrm{exp}} = (V,E)$ be any connected simple $3$-regular $\eta$-edge-expander on even $n = |V| \ge 4$ vertices ($\frac{\eta}{3} n > 4$, $M = \frac{3}{2}n$) with odd charge $\sigma$, let $m \ge 1$, $\{A_v\}_{v\in V} \subset \Sym_m(\R)_{++}$ with $\lambda_{\min}(A_v) \ge \lambda_0 > 0$, and $\varepsilon > 0$. Then the degree-$3$ $m \times m$ matrix polynomial $F_A(\mathbf{X}) := \sum_{v \in V}(1 - (-1)^{\sigma(v)}\prod_{e \ni v} t_{\mathcal{X}}(X_e)) A_v$ satisfies $F_A(\mathbf{X}) \succeq 2\lambda_0 I_m$ on $\mathcal{X}^M$, yet admits no degree-$2R$ $m \times m$ Matrix-Putinar certificate of $F_A \succeq \varepsilon I_m$ for any $1 \le R < \frac{\eta}{6} n = \frac{\eta}{9} M$, and no degree-$2R$ Full Matrix-Schm\"udgen certificate (with arbitrary Kronecker inner multiplicities) for any $1 \le R < \frac{\eta}{12} n = \frac{\eta}{18} M$.
\end{enumerate}
\end{theorem}

\noindent\emph{In words (Theorem~\ref{thm:ncsos-phases}):} For two infinite families of two-party Bell inequalities, we determine at every proposed bound $\gamma$ exactly whether classical and quantum sum-of-squares certificates exist and their minimum degrees.

\begin{theorem}[Complete Non-Commutative vs.\ Commutative $\SoS$ Phase Diagrams]\label{thm:ncsos-phases}
Modulo the bipartite Bell ideal $\mathcal{I}_{\mathrm{Bell},n} := \langle A_u^2 - 1,\, B_v^2 - 1,\, [A_u, B_v] \rangle$:
\begin{enumerate}
  \item[\textup{(a)}] \emph{Connected three-regime classification with additive gap $\ge 2^d$:} For all integers $m \ge 1$ and $d \ge 2$, the odd-cycle $\times$ hypercube Laplacian XOR Bell inequality $\mathcal{B}_{L(C_{2m+1}\square Q_d)}$ ($n = 2^d(2m+1)$ vertices) has exact classical maximum $\beta_C = 2^d(2d(2m+1) + 8m)$ and quantum maximum $\beta_Q = 2^d(2m+1)(2d + 2 + 2\cos\frac{\pi}{2m+1})$ with additive gap $\beta_Q - \beta_C \ge 2^d = \Theta(n/m)$ ($> 2 \cdot 2^d$ for $m \ge 2$). For $\gamma I - \mathcal{B}_{L(C_{2m+1}\square Q_d)}$: neither $\NCSoS$ nor $\SoS$ exists for $\gamma < \beta_C$; on $\gamma \in [\beta_C, \beta_Q)$, $\NCSoS = \infty$ (witnessed by $1$-qubit-per-party observables on $|\Phi^+\rangle$) whereas commutative $\SoS$ has exact degree $d_{\SoS}(\gamma) = 4$; and for $\gamma \ge \beta_Q$, both $\NCSoS = 2$ and $\SoS = 2$.
  \item[\textup{(b)}] \emph{Four-regime growing-degree classification:} For all integers $m \ge 1$ and $s \ge 2$, the odd-cycle $\times$ odd-clique Laplacian XOR Bell inequality $\mathcal{B}_{L(C_{2m+1}\square K_{2s+1})}$ ($n = (2s+1)(2m+1)$) has $\beta_C = 4s(s+1)(2m+1) + 8(2s+1)m$, $\beta_* := \beta_C + 2m + 1$, and $\beta_Q = (2s+1)(2m+1)(2s + 3 + 2\cos\frac{\pi}{2m+1})$ with gap $\beta_Q - \beta_C \ge 2m + 2s + 2$. For $\gamma I - \mathcal{B}_{L(C_{2m+1}\square K_{2s+1})}$: neither exists for $\gamma < \beta_C$; on $[\beta_C, \beta_*)$ (width $2m+1$), $\NCSoS = \infty$ whereas exact $d_{\SoS}(\gamma) = 2s + 2$; on $[\beta_*, \beta_Q)$ (width $\ge 2s+1$), $\NCSoS = \infty$ (witnessed by $1$-qubit-per-party observables) whereas exact $d_{\SoS}(\gamma) = 4$; and for $\gamma \ge \beta_Q$, both $\NCSoS = 2$ and $\SoS = 2$.
\end{enumerate}
\end{theorem}

\section{Non-Commuting Variables: Step-by-Step versus One-Shot Proofs}\label{sec:nc-pc-ns}

Here we show that, in non-commuting variables, a step-by-step proof can require exponentially fewer written-out monomials than every one-shot proof over any nonzero ring, proving Theorem~\ref{thm:nc-pc-ns} (Figure~\ref{fig:ncpc-vs-ncns}). Work in the free associative $R$-algebra $R\langle X\rangle := R \otimes_{\Z}\Z\langle X\rangle$ (with scalars in $R$ commuting with $X$) over a field $\F$ or an arbitrary nonzero unital associative ring $R$ ($1_R \neq 0_R$), where $X$ is a finite set of non-commuting indeterminates. A \emph{monomial} is a word $w \in X^*$ (empty word~$1$), and for $p = \sum_{w\in X^*} c_w w \in R\langle X\rangle$ its support is $\supp(p) := \{w \in X^* : c_w \neq 0_R\}$ with monomial count $|p|_{\mathrm{mon}} := |\supp(p)|$. When $R = \F$ is a field, $\mathcal{F}_{\mathrm{comm}}$ denotes the image of $\mathcal{F} \subset \F\langle X\rangle$ under the abelianization homomorphism $\F\langle X\rangle \to \F[X]$.

Given a finite axiom set $\mathcal{F} \subset R\langle X\rangle$, a dynamic \emph{non-commutative polynomial calculus} refutation $\Pi = (f_1,\dots,f_L)$ with $f_L = 1_R$ starts from axioms in $\mathcal{F}$ and advances by $R$-linear combinations $c_1 f_i + c_2 f_j$ ($c_1, c_2 \in R$) and variable multiplication: left multiplication $x f_i$ in $\NCPC^{\mathrm{left}}/R$, right multiplication $f_i x$ in $\NCPC^{\mathrm{right}}/R$, or both $x f_i$ and $f_i x$ in $\NCPC^{\text{2-sided}}/R$ ($x \in X$). Its degree is $\max_\ell \deg(f_\ell)$ and its monomial-sum size is $\sum_\ell |f_\ell|_{\mathrm{mon}}$. A static \emph{non-commutative Nullstellensatz} refutation expresses $1_R = \sum_{i} L_i f_i$ (in $\NCNS^{\mathrm{left}}/R$) or $1_R = \sum_{i,r} L_{i,r} f_i R_{i,r}$ (in $\NCNS^{\text{2-sided}}/R$), with degree $\max_{i,r} \deg(L_{i,r} f_i R_{i,r})$ (here $\deg(\cdot)$ is the maximum degree among terms, taking $\infty$ if no refutation exists).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  font=\footnotesize,
  sbox/.style={draw=black!75, rounded corners=2pt, line width=0.55pt, align=center, execute at begin node=\centering, inner sep=4pt, minimum height=1.85cm},
  arr/.style={->, >=stealth, thick, draw=black!75}
]
\node[font=\footnotesize\bfseries, anchor=west, text=green!45!black] at (0, 2.75) {Step-by-step proof ($\NCPC^{\mathrm{left}}/R$): Degree $2$, $(2k+1)n + 3$ Lines, $O(k^2 n)$ Monomials};
\node[sbox, fill=holdsK!30, text width=3.8cm] (d1) at (2.05, 1.30) {\textbf{Equation chain} $\mathcal{F}_{\mathrm{exp},k}^{(n)}$\\$x_0 = 0,\; x_n = 1_R$,\\$f_t := x_t - \sum_{j=1}^k a_j x_{t-1} = 0$};
\node[sbox, fill=holdsK!50, text width=4.3cm] (d2) at (6.80, 1.30) {\textbf{Left multiplication}\\From $x_{t-1}=0$, form $a_j x_{t-1}$\\($2k+1$ lines per step, degree~$2$)};
\node[sbox, fill=holdsK!75, text width=4.0cm] (d3) at (11.80, 1.30) {\textbf{Short dynamic refutation}\\Derives $x_n=0$, then $1_R$\\in $O(k^2 n)$ total monomials};
\draw[arr] (d1) -- (d2);
\draw[arr] (d2) -- (d3);

\node[font=\footnotesize\bfseries, anchor=west, text=ruledNow] at (0, -0.25) {One-shot two-sided proof ($\NCNS^{\text{2-sided}}/R$): Degree $\ge n + 1$, $\ge k^n$ Monomials};
\node[sbox, fill=priorK, text width=3.8cm] (s1) at (2.05, -1.70) {\textbf{One-shot certificate}\\$1_R = \sum L_{0,r} x_0 R_{0,r}$\\$+ \sum L_{t,r} f_t R_{t,r} + \dots$};
\node[sbox, fill=ruledBefore, text width=4.4cm] (s2) at (6.80, -1.70) {\textbf{One test map per word $u_0$}\\Map $\Theta_{u_0}$ ($u_0 \in \{a_1,\dots,a_k\}^n$)\\zeroes every $f_t$ and $x_n - 1_R$};
\node[sbox, fill=ruledNow!25, text width=4.0cm] (s3) at (11.80, -1.70) {\textbf{At least $k^n$ monomials}\\Each $L_{0,r}$ monomial serves\\at most one word $u_0$\\(out of $k^n$ words)};
\draw[arr] (s1) -- (s2);
\draw[arr] (s2) -- (s3);
\end{tikzpicture}
\caption{\textbf{Top: step by step, $O(k^2 n)$ monomials suffice. Bottom: a one-shot proof needs at least $k^n$ written-out monomials, exponentially more (Theorem~\ref{thm:nc-pc-ns}(3)).} Here $f_t := x_t - \sum_{j=1}^k a_j x_{t-1}$ ($1 \le t \le n$) over any nonzero unital associative ring $R$. Dynamic left polynomial calculus derives $x_n = 0$ and then $1_R$ at degree~$2$ in $O(k^2 n)$ total monomials. In contrast, for each of the $k^n$ length-$n$ words $u_0 \in \{a_1,\dots,a_k\}^n$, a deterministic stack-deletion ring homomorphism $\Theta_{u_0}$ annihilates every $f_t$ and $x_n - 1_R$ while ensuring that each monomial in the left multipliers $L_{0,r}$ of $x_0$ can contribute to $1_R$ for at most one word $u_0$, forcing degree $\ge n + 1$ and at least $k^n$ distinct monomials (the $k^n$ left-multiplier support bound is attained by $L_{0,1} = (a_1+\dots+a_k)^n$).}
\label{fig:ncpc-vs-ncns}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:nc-pc-ns}]
(1) \emph{All-field matrix-projector soundness and exact commutator simulation:} Commutatively, $(xy-yx)z - 1 = -1$ has $\deg_{\PC/\F}((\mathcal{F}_{\mathrm{proj}})_{\mathrm{comm}}) = 0$. Over the algebraic closure $\overline{\F}$, define $2 \times 2$ matrices $X := \bigl(\begin{smallmatrix} 1 & 0 \\ 0 & 0 \end{smallmatrix}\bigr)$ and $Y := \bigl(\begin{smallmatrix} a & b \\ c & 1-a \end{smallmatrix}\bigr)$, choosing $a = b = c = \frac{1}{2}$ when $\operatorname{char}\F \neq 2$ and $a = \omega \in \F_4 \setminus \F_2$ (satisfying $\omega^2 + \omega + 1 = 0$), $b = c = 1$ when $\operatorname{char}\F = 2$. In both cases $X^2 = X$ and $Y^2 = Y$, while $XY - YX = \bigl(\begin{smallmatrix} 0 & b \\ -c & 0 \end{smallmatrix}\bigr)$ has determinant $bc \neq 0$, hence is invertible in $M_2(\overline{\F})$. Setting $Z := (XY - YX)^{-1}$ yields a unital $\F$-algebra homomorphism $\F\langle x,y,z\rangle \to M_2(\overline{\F})$ annihilating $\mathcal{F}_{\mathrm{proj}}$ while sending $1 \mapsto I_2 \neq 0$, proving $1 \notin \langle\mathcal{F}_{\mathrm{proj}}\rangle$ and $\deg_{\NCPC^{\text{2-sided}}/\F}(\mathcal{F}_{\mathrm{proj}}) = \infty$.

For commutator simulation, abelianization maps any degree-$d'$ $\NCPC^{\text{2-sided}}/\F$ refutation of $\mathcal{F} \cup \mathcal{C}_n$ to a degree-$\le d'$ $\PC/\F$ refutation of $\mathcal{F}_{\mathrm{comm}}$, giving $\deg_{\NCPC^{\text{2-sided}}/\F}(\mathcal{F}\cup\mathcal{C}_n) \ge D$. Conversely, fix any word $w \in \{x_1,\dots,x_n\}^*$ of length $d \le D$, and let $\mathrm{sort}(w)$ be its lexicographically sorted monomial. Bubble-sorting $w$ into $\mathrm{sort}(w)$ takes $q \le \binom{d}{2}$ adjacent swaps $w_{j-1} - w_j = u_j(x_a x_b - x_b x_a)v_j$ ($a > b$, $|u_j| + |v_j| = d - 2$). Each swap $w_{j-1} - w_j$ is derived from $-(x_b x_a - x_a x_b)$ (one scalar negation of $x_b x_a - x_a x_b \in \mathcal{C}_n$, since $b < a$) in $d - 2$ left/right variable multiplications at degree $\le d \le D$ using $O(d)$ monomial occurrences; accumulating $w_0 - w_j = (w_0 - w_{j-1}) + (w_{j-1} - w_j)$ as a $2$-monomial line derives $w - \mathrm{sort}(w)$ in degree $\le D$ and $O(d^3) \le O(D^3)$ total monomial occurrences. Now simulate every line of the degree-$D$ $\PC/\F$ refutation $\Pi$ by maintaining the sorted normal form $\mathrm{sort}(f)$ of each line $f$ in $\Pi$: for every used axiom $A \in \mathcal{F}_{\mathrm{used}}$ (having $|A|_{\mathrm{mon}}$ monomials) and every variable multiplication $x_\nu \cdot \mathrm{sort}(f)$ of $\Pi$ (having $M_t$ monomials), sort each monomial $w$ individually in $O(D^3)$ monomial occurrences and sum $\sum_w c_w(w - \mathrm{sort}(w))$ via a balanced binary addition tree of depth $\lceil\log_2 M_t\rceil$ (each of the $M_t$ leaves contributes at most two monomials to its unique ancestor at each tree level, costing $O(M_t\log(M_t+2))$ monomial occurrences), then subtract from $A$ (resp.\ $x_\nu \cdot \mathrm{sort}(f)$) to obtain $\mathrm{sort}(A)$ (resp.\ $\mathrm{sort}(x_\nu f)$) at degree $\le D$. Linear combinations in $\Pi$ carry over verbatim on sorted forms (contributing at most $S_{\mathrm{occ}}$ monomial occurrences across the $L_{\mathrm{pc}}$ lines, since zero-monomial lines contribute~$0$). Summing across all lines of $\Pi$ yields exact degree $D$ and total monomial-sum size $O(D^3(S_{\mathrm{occ}} + S_{\mathrm{ax}}) + (S_{\mathrm{occ}} + S_{\mathrm{ax}})\log(S_{\mathrm{occ}} + S_{\mathrm{ax}} + 2) + L_{\mathrm{pc}})$.

(2) \emph{One-sided vs.\ two-sided and exact degree dichotomies:} On $\{xy - 1,\, y\}$, the left identity $(-1)(xy-1) + x\cdot y = 1$ gives $\deg_{\NCNS^{\mathrm{left}}} = \deg_{\NCPC^{\mathrm{left}}} = 2$, whereas the $\F$-linear functional $\lambda(w) := \one[w = (xy)^k\text{ for some }k\ge 0]$ satisfies $\lambda(1) = 1$, $\lambda((xy-1)u) = 0$, and $\lambda(y u) = 0$ for every word $u$ (no word starting with $y$ equals $(xy)^k$), forcing $\deg_{\NCPC^{\mathrm{right}}} = \infty$. On $\{xyz - 1,\, y\}$, $(-1)(xyz-1) + x\cdot y\cdot z = 1$ gives two-sided degree~$3$, whereas $\lambda_3(w) := \one[w = (xyz)^k]$ vanishes on both the left ideal $\langle xyz-1, y\rangle_{\mathrm{left}}$ and the right ideal $\langle xyz-1, y\rangle_{\mathrm{right}}$ while $\lambda_3(1) = 1$, forcing $\deg_{\NCPC^{\mathrm{left}}} = \deg_{\NCPC^{\mathrm{right}}} = \infty$.

For $\mathcal{F}_d^{(n)} = \{x_0,\, x_1 - x_0^d,\dots, x_n - x_{n-1}^d,\, x_n - 1\}$ ($d \ge 2, n \ge 1$), dynamic $\NCPC^{\mathrm{left}}$ derives $x_k = 0$ inductively from $x_{k-1} = 0$ via $d-1$ left multiplications by $x_{k-1}$ at degree~$d$, then $1 = x_n - (x_n - 1)$. For static $\NCNS^{\mathrm{left}}$, descending telescoping
\[
1 \;=\; -(x_n - 1) + \sum_{k=1}^n \bigl(x_{n-1}^{d-1}\cdots x_k^{d-1}\bigr)\bigl(x_k - x_{k-1}^d\bigr) + \bigl(x_{n-1}^{d-1}\cdots x_0^{d-1}\bigr)x_0
\]
(with empty product $= 1$ at $k=n$) achieves degree $(d-1)n + 1$. Conversely, applying the $\F$-algebra homomorphism $\phi : \F\langle x_0,\dots,x_n\rangle \to \F[t]$ defined by $\phi(x_k) := t^{d^k}$ sends every $x_k - x_{k-1}^d \mapsto 0$ and collapses any degree-$D$ two-sided refutation to $A(t)\,t \equiv 1 \pmod{t^{d^n} - 1}$, where $A(t)$ is a linear combination of monomials $\phi(w)$ for words $w = x_{i_1}\cdots x_{i_\ell}$ of length $\ell \le D - 1$. Extracting the constant term modulo $t^{d^n}-1$ forces some word $w$ of length $\ell \le D - 1$ with $\sum_{j=1}^\ell d^{i_j} \equiv -1 \pmod{d^n}$; replacing any occurrence of $x_n$ by $1$ (reducing mod $t^{d^n}-1$) yields $\sum_{i_j \le n-1} d^{i_j} = m\cdot d^n - 1$ for some integer $m \ge 1$. Since the base-$d$ digit sum $s_d(\cdot)$ is subadditive and $s_d(d^{i_j}) = 1$, we get $D - 1 \ge \ell \ge s_d(m\cdot d^n - 1) = s_d(m - 1) + (d-1)n \ge (d-1)n$, proving $\deg_{\NCNS^{\text{2-sided}}} \ge (d-1)n + 1$.

(3) \emph{Exact full two-sided $\ge k^n$ monomial-size separation over every nonzero unital associative ring $R$:} Dynamic $\NCPC^{\mathrm{left}}/R$ derives $x_t$ from $x_{t-1}$ via $k$ left multiplications $a_j x_{t-1}$ (degree~$2$), $k - 1$ additions to form $\sum_{j=1}^k a_j x_{t-1}$, one axiom download of $x_t - \sum_{j=1}^k a_j x_{t-1}$, and one addition ($2k+1$ lines per step; total $(2k+1)n + 3$ lines and $O(k^2 n)$ total monomials), while telescoping with $L_{0,1} = (a_1 + \dots + a_k)^n$ attains equality ($k^n$ monomials, degree $n+1$).

For the full two-sided lower bound over an arbitrary nonzero unital associative ring $R$, let $\Sigma := \{a_1,\dots,a_k\}$ and define the free left $R$-module $W := \bigoplus_{w \in \Sigma^*} R\cdot w$. For each length-$n$ word $u_0 = u_{0,1}\cdots u_{0,n} \in \Sigma^n$, define a unital ring homomorphism $\Theta_{u_0} : R\langle X\rangle \to \mathrm{End}_{\Z}(W)$ by sending each scalar $c \in R$ to left-multiplication $L_c$, each $a_j \in \Sigma$ to left-deletion
\[
\Theta_{u_0}(a_j)(c\cdot a_\ell w) \;:=\; \delta_{j,\ell}\,c\cdot w, \qquad \Theta_{u_0}(a_j)(c\cdot 1) \;:=\; 0 \qquad (c \in R,\ w \in \Sigma^*),
\]
and each $x_t$ ($0 \le t \le n$) to suffix-prepending
\[
\Theta_{u_0}(x_t)(c\cdot w) \;:=\; c\cdot (u_{0,t+1}\cdots u_{0,n} w) \qquad (\text{with }\Theta_{u_0}(x_n) = \mathrm{id}_W).
\]
Directly $\Theta_{u_0}(x_n - 1_R) = 0$, and for every $t \in [n]$ and $c\cdot w \in W$,
\[
\Theta_{u_0}\!\Bigl(\sum_{j=1}^k a_j x_{t-1}\Bigr)(c\cdot w) \;=\; \sum_{j=1}^k \Theta_{u_0}(a_j)\bigl(c\cdot u_{0,t}\cdots u_{0,n} w\bigr) \;=\; c\cdot(u_{0,t+1}\cdots u_{0,n} w) \;=\; \Theta_{u_0}(x_t)(c\cdot w),
\]
so $\Theta_{u_0}(x_t - \sum_{j=1}^k a_j x_{t-1}) = 0$ identically on $W$. Applying $\Theta_{u_0}$ to any full two-sided $\NCNS^{\text{2-sided}}/R$ refutation and evaluating on $1_R\cdot 1 \in W$ therefore kills every non-$x_0$ term, leaving
\[
1_R\cdot 1 \;=\; \sum_{r=1}^{M_0} \Theta_{u_0}(L_{0,r})\,\Theta_{u_0}(x_0)\,\Theta_{u_0}(R_{0,r})(1_R\cdot 1).
\]
Every basis term produced by $\Theta_{u_0}(x_0)\Theta_{u_0}(R_{0,r})(1_R\cdot 1)$ has the form $c\cdot(u_0 w)$ for some $c \in R$ and $w \in \Sigma^*$. Fix any single left-multiplier monomial $p = \ell_s\cdots\ell_1 \in X^*$ ($s \ge 0$) and any $w \in \Sigma^*$. Define the deterministic \emph{height sequence} $h_0 := n$, $h_i := h_{i-1} + (n - t)$ if $\ell_i = x_t$, $h_i := h_{i-1} - 1$ if $\ell_i \in \Sigma$ (note $(h_i)$ depends solely on $p$, not on $u_0$ or $w$), and its running minimum $m_i := \min(h_0,\dots,h_i)$. By induction on $i = 0,1,\dots,s$, whenever $\Theta_{u_0}(\ell_i\cdots\ell_1)(c\cdot u_0 w) \neq 0$, it equals $c\cdot v_i$ for a word $v_i \in \Sigma^*$ of length $h_i + |w|$ whose bottom (rightmost) $m_i + |w|$ letters (whenever $m_i \ge 1$) are $u_{0,n-m_i+1}\cdots u_{0,n} w$. If $\Theta_{u_0}(p)(c\cdot u_0 w) = c\cdot 1$, then $m_s \le h_s = -|w| \le 0$. Because $m_0 = n$ and $m_i$ decreases by at most~$1$ per step, for each $j \in [n]$ there is a unique first index $i_j \in [s]$ (determined solely by $p$) with $m_{i_j-1} = n - j + 1$ and $m_{i_j} = n - j$; at step $i_j$, the word length drops from $(n-j+1)+|w|$ to $(n-j)+|w|$, so $\ell_{i_j} \in \Sigma$ must delete the top letter $u_{0,j}$ of the surviving suffix $u_{0,j}\cdots u_{0,n} w$, forcing $\ell_{i_j} = u_{0,j}$. Hence $s \ge n$ (moreover, every surviving word in the collected product $L_{0,r} x_0 R_{0,r}$ contains $x_0$, and any word of length $\le n$ has fewer than $n$ operators preceding its leftmost $x_0$; since $x_0$ prepends a word of length $n$ while each operator in $X$ decreases word length by at most $1$, every resulting basis word has length $\ge 1$ and hence zero empty-word coefficient under $\Theta_{u_0}$ on $1_R \cdot 1$, forcing collected degree $\ge n + 1$) and each monomial $p \in \bigcup_{r=1}^{M_0}\supp(L_{0,r})$ can contribute a nonzero multiple of $1_R\cdot 1$ for at most \emph{one} target word $u_0(p) := \ell_{i_1}\cdots\ell_{i_n} \in \Sigma^n$. Since $1_R \neq 0_R$ requires a nonzero contribution for all $k^n$ words $u_0 \in \Sigma^n$, we conclude $\sum_{r=1}^{M_0} |L_{0,r}|_{\mathrm{mon}} \ge |\bigcup_{r=1}^{M_0}\supp(L_{0,r})| \ge k^n$.
\end{proof}

\begin{remark}[Monomial size versus formula and commutative size]\label{rem:nc-formula-size}
The exponential lower bound $\ge k^n$ of Theorem~\ref{thm:nc-pc-ns}(3) measures \emph{expanded monomial size} in the free algebra $R\langle X\rangle$ (the input $\mathcal{F}_{\mathrm{exp},k}^{(n)}$ itself has $O(kn)$ monomials): written as an algebraic formula, the static multiplier $(a_1+\dots+a_k)^n$ has size $O(kn)$, and in commuting variables it has at most $\binom{n+k-1}{k-1} = O_k(n^{k-1})$ monomials.
\end{remark}

\section{Memory Lower Bounds for Proofs with Strong Lines}\label{sec:frege-space}

Here we show that even proofs with rich group-product, halfspace, or congruence lines need large working memory on lifted formulas unless they repeatedly load input axioms, proving Theorem~\ref{thm:frege-space}. Let $F$ be an unsatisfiable $w_0$-CNF ($\bot \notin F$) on $N$ variables. An \emph{Atserias--Dalmau $D_{\mathrm{AD}}$-extendable family}~\cite{AD08} ($D_{\mathrm{AD}} \ge w_0 \ge 1$) is a non-empty family $\mathcal{H}$ of partial assignments $\alpha : \dom(\alpha) \to \{0,1\}$ ($|\dom(\alpha)| \le D_{\mathrm{AD}}$) that is downward-closed under restriction, falsifies no clause of $F$, and satisfies: whenever $\alpha \in \mathcal{H}$ has $|\dom(\alpha)| < D_{\mathrm{AD}}$ and $i \in [N] \setminus \dom(\alpha)$, there exists $\beta \in \mathcal{H}$ extending $\alpha$ with $\dom(\beta) = \dom(\alpha) \cup \{i\}$.

For a gadget $g : \{0,1\}^B \to \{0,1\}$, in the lifted formula $\Phi := F \circ g$ on $N_{\mathrm{tot}} := N B$ Boolean variables (grouped into $N$ disjoint blocks $\mathbf{y}_1,\dots,\mathbf{y}_N \in \{0,1\}^B$), \emph{each base clause $C \in F$ is downloadable as one semantic block-axiom $C \circ g$} (equivalently, the Boolean predicate $C(g(\mathbf{y}_1),\dots,g(\mathbf{y}_N)) \in \{0,1\}$). In the \emph{full-erasure non-monotone semantic Frege space model} over a gate class $\mathcal{C}$, a refutation $\Pi = (\mathcal{M}_0,\dots,\mathcal{M}_T)$ ($\mathcal{M}_t = \mathcal{A}_t \sqcup \mathcal{D}_t$, $\mathcal{M}_0 = \emptyset$, $\bot \in \mathcal{D}_T$) advances by axiom downloads (adding one block-axiom $C \circ g \in \Phi$ to $\mathcal{A}_t$; total download count $T_{\mathrm{dl}}$), arbitrary erasures, and arbitrary-fan-in sound semantic inferences $\mathcal{M}_t \models C_{\mathrm{new}}$, where each derived line is an arbitrary Boolean function of gates from $\mathcal{C}$. Write $s_{\mathrm{ax}} := \max_t |\mathcal{A}_t|$, let $S_{\mathrm{grp}}$ (resp.\ $S_{\LTF}, S_{\mathrm{lin}}$) denote the peak number of distinct live gates of each type appearing across $\mathcal{D}_t$, let $\Sat(\mathcal{D}_t)$ denote the set of assignments satisfying every line of $\mathcal{D}_t$, and let $\blk(\mathcal{A}_t) \subseteq [N]$ denote the set of base variables whose blocks are mentioned by $\mathcal{A}_t$ (so $|\blk(\mathcal{A}_t)| \le s_{\mathrm{ax}} w_0$).

For $r_0 := d + 1 \ge 2$ and block length $K \ge 1$, partition the $N_{\mathrm{tot}} := N r_0 K$ Boolean variables into $r_0$ global player blocks $\mathbf{y} = (\mathbf{y}^{(1)},\dots,\mathbf{y}^{(r_0)})$ where $\mathbf{y}^{(a)} = (\mathbf{y}_1^{(a)},\dots,\mathbf{y}_N^{(a)}) \in (\{0,1\}^K)^N$, put $\mathbf{y}_i := (\mathbf{y}_i^{(1)},\dots,\mathbf{y}_i^{(r_0)}) \in (\{0,1\}^K)^{r_0}$ for each $i \in [N]$, set $\GIP_{r_0,K}(\mathbf{y}_i) := \bigoplus_{j=1}^K \prod_{a=1}^{r_0} y_{i,j}^{(a)}$, and let $\Phi := F \circ \GIP_{r_0,K}$. In the lifted simple $3$-regular expander Tseitin formula $\Tseitin_2 \circ \GIP_{r_0,K}$ (and $\Tseitin_2 \circ \IP_K$ below), each vertex $v \in V$ can be encoded either as the $4$ lifted Boolean block-clauses for $v$ or as the single degree-$(d+1)$ (resp.\ degree-$2$) algebraic vertex-parity axiom $P_v : \sum_{e \ni v} \GIP_{r_0,K}(\mathbf{y}_e) - \sigma(v) = 0$ over $\F_2$ (total formula size $O_d(N^2)$ for $K = \Theta_d(N)$, resp.\ $O(N^2(\log N)^2)$ for $K = \Theta(N(\log N)^2)$), on which syntactic $\PC/\F_2$ operates directly. Because each bundled parity axiom $P_v$ mentions the same $w_0 = 3$ base blocks $\{e \in E : e \ni v\}$ and every partial assignment $\alpha \in \mathcal{H}$ whose domain covers those $3$ blocks satisfies all $4$ clauses for $v$ and hence satisfies $P_v$, the space--download density proofs below apply with identical constants whether downloads are block-clauses or bundled parity axioms; for decision-DAG refutations with bundled parity-axiom leaves, the same depth bound follows by the signed correlation estimate noted at the end of the proof of Theorem~\ref{thm:frege-space}(a). For the $T = \infty$ depth bound, a \emph{mixed-group decision-DAG refutation} $\Pi$ of $\Phi$ is a rooted directed acyclic graph of arbitrary size whose internal nodes each query one global gate from $\bigcup_{G \in \mathcal{G}_D}\mathrm{GrpProd}_{r_0}^{(\tau)}/G$ (branching on its $\{0,1\}$ outcome) and whose leaves are each labeled by a block-axiom $C_\ell \circ \GIP_{r_0,K}$ ($C_\ell \in F$; or a bundled vertex-parity axiom $P_v$) falsified by every assignment reaching leaf $\ell$; its depth $d_{\mathrm{grp}}$ is the maximum root-to-leaf path length.

\subsection{Peter--Weyl SVD Cylinder-Norm Lemma and Proof of Theorem~\ref{thm:frege-space}(a)}\label{subsec:peter-weyl}

Recall $\mathcal{G}_D := \mathcal{G}_D^{\mathrm{fin}} \cup \mathcal{G}_D^{\mathrm{va}}$, where $\mathcal{G}_D^{\mathrm{fin}}$ consists of all finite groups $G$ with $d_{\max}(G) := \max_{\rho\in\widehat{G}}\dim(\rho) \le D$ and $\mathcal{G}_D^{\mathrm{va}}$ consists of all finite or infinite virtually-abelian groups admitting a normal abelian subgroup $A \trianglelefteq G$ of index $[G:A] \le D$. A global $r_0$-party $\tau$-target group-product gate over $G \in \mathcal{G}_D$ on $(\{0,1\}^{KN})^{r_0}$ is any predicate $\one[g_1(\mathbf{y}^{(-1)})\cdots g_{r_0}(\mathbf{y}^{(-r_0)}) \in S]$, where $\mathbf{y}^{(-a)}$ omits player~$a$'s entire global block $\mathbf{y}^{(a)} \in (\{0,1\}^K)^N$, each $g_a : (\{0,1\}^{KN})^{r_0-1} \to G$ is an arbitrary (unbounded-degree) $G$-valued function, and $|S| \le \tau$. Fixing all blocks $i \neq i^*$ restricts any such global gate to a single-block gate on $(\{0,1\}^K)^{r_0}$ over the same group $G$; moreover, when $D = 1$ (abelian $G$) and $r_0 = d + 1$, every degree-$\le d$ multilinear polynomial over $G$ has every monomial missing at least one of the $d+1$ players and therefore decomposes as $\sum_{a=1}^{r_0} g_a(\mathbf{y}^{(-a)})$, so $\mathcal{G}_1$ subsumes all degree-$\le d$ polynomial-equality gates over arbitrary finite and infinite abelian groups. For $\mathbf{u},\mathbf{v} \in \{0,1\}^K$, write $\Delta(\mathbf{u},\mathbf{v}) := \{j \in [K] : u_j \neq v_j\}$.

\begin{lemma}[Peter--Weyl SVD Cylinder-Norm Lemma]\label{lem:peter-weyl}
For $r_0 = d + 1 \ge 2$ and $f : (\{0,1\}^K)^{r_0} \to \C$, define the multiparty complex cylinder-norm
\[
\nu_{r_0}^{\C}(f) \;:=\; \inf\left\{\sum_{\ell=1}^M |c_\ell| \;:\; f(\mathbf{y}) = \sum_{\ell=1}^M c_\ell \prod_{a=1}^{r_0}\phi_{\ell,a}(\mathbf{y}^{(-a)}),\;\; |\phi_{\ell,a}| \le 1\right\}.
\]
\begin{enumerate}
  \item[\textup{(1)}] $\nu_{r_0}^{\C}$ is subadditive and submultiplicative, $\eta_{r_0,K} := \E_{\mathbf{y}}[(-1)^{\GIP_{r_0,K}(\mathbf{y})}] = (1 - 2^{-d})^K$, and $|\E_{\mathbf{y}}[f(\mathbf{y})(-1)^{\GIP_{r_0,K}(\mathbf{y})}]| \le \nu_{r_0}^{\C}(f)(1 - 2^{-d})^{K/2^d} \le \nu_{r_0}^{\C}(f)\exp(-K/4^d)$.
  \item[\textup{(2)}] For every finite group $G$, every $g_a : (\{0,1\}^K)^{r_0-1} \to G$, and every $S \subseteq G$,
  \[
  \nu_{r_0}^{\C}\!\bigl(\one[g_1(\mathbf{y}^{(-1)})\cdots g_{r_0}(\mathbf{y}^{(-r_0)}) \in S]\bigr) \;\le\; \sqrt{|S|}\, d_{\max}(G)^{r_0-1}.
  \]
  \item[\textup{(3)}] For every (finite or infinite) group $G$ with a normal abelian subgroup $A \trianglelefteq G$ of index $D_0 := [G:A] \le D$, every $g_a$, and every finite $S \subseteq G$ with $|S| \le \tau$,
  \[
  \nu_{r_0}^{\C}\!\bigl(\one[g_1(\mathbf{y}^{(-1)})\cdots g_{r_0}(\mathbf{y}^{(-r_0)}) \in S]\bigr) \;\le\; \min\bigl(\tau,\sqrt{D\tau}\bigr) D^{r_0-1} \;=:\; \Lambda(D,\tau,r_0).
  \]
  \item[\textup{(4)}] Putting $\Lambda := \Lambda(D,\tau,r_0)$, every Boolean combination $E$ of $S_{\mathrm{grp}}$ gates over $\mathcal{G}_D$ obeys $\nu_{r_0}^{\C}(E) \le (2\Lambda + 1)^{S_{\mathrm{grp}}}$, and every sign-cell $\mathcal{R}$ of $d_{\mathrm{grp}}$ such gates obeys $\nu_{r_0}^{\C}(\one_{\mathcal{R}}) \le (\Lambda + 1)^{d_{\mathrm{grp}}}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Subadditivity and submultiplicativity are immediate. For a bounded cylinder product $\Phi_m = \prod_{a=1}^{m+1}\phi_a(\mathbf{y}^{(-a)})$ ($|\phi_a| \le 1$) on $m+1$ inputs and $F_{m,M}(\mathbf{y}) := \prod_{j\in M}(-1)^{\prod_{a=1}^{m+1} y_j^{(a)}}$, induction on $m \in \{0,\dots,d\}$ (following~\cite{BNS92}) gives $|\E[\Phi_m F_{m,M}]|^{2^m} \le (1 - 2^{-m})^{|M|}$: at $m=0$, $\Phi_0$ is independent of $\mathbf{y}^{(1)}$ giving $0^{|M|}$ (with $0^0 := 1$); for $m \ge 1$, factoring out $|\phi_1| \le 1$, applying Cauchy--Schwarz over $\mathbf{y}^{(2\dots m+1)}$, expanding the square over two independent copies $\mathbf{u},\mathbf{v} \in \{0,1\}^K$ of $\mathbf{y}^{(1)}$, and raising to power $2^{m-1}$ via Jensen's inequality before invoking the induction hypothesis gives $|\E[\Phi_m F_{m,M}]|^{2^m} \le \E_{\mathbf{u},\mathbf{v}}[(1 - 2^{-(m-1)})^{|M \cap \Delta(\mathbf{u},\mathbf{v})|}] = (1 - 2^{-m})^{|M|}$. Setting $m=d, M=[K]$ proves (1).

(2) Let $\widehat{G}$ be a complete set of irreducible unitary representations $\rho : G \to U(d_\rho)$ ($\sum_{\rho\in\widehat{G}} d_\rho^2 = |G|$, \cite{Ser77}), and set $\widehat{S}(\rho) := \sum_{h\in S}\rho(h)$. By Schur orthogonality and Plancherel,
\[
\one[g \in S] = \frac{1}{|G|}\sum_{\rho\in\widehat{G}} d_\rho \Tr(\widehat{S}(\rho)^*\rho(g)), \qquad \frac{1}{|G|}\sum_{\rho\in\widehat{G}} d_\rho \|\widehat{S}(\rho)\|_F^2 = |S|.
\]
Writing the SVD $\widehat{S}(\rho) = U_\rho\Sigma_\rho V_\rho^*$ ($\Sigma_\rho = \operatorname{diag}(\sigma_{\rho,1},\dots,\sigma_{\rho,d_\rho})$) and substituting $g = g_1\cdots g_{r_0}$, trace cyclicity yields
\[
\Tr(\widehat{S}(\rho)^*\rho(g_1)\cdots\rho(g_{r_0})) \;=\; \sum_{i_1,\dots,i_{r_0}=1}^{d_\rho} \sigma_{\rho,i_1}\,(U_\rho^*\rho(g_1))_{i_1,i_2}\,\rho(g_2)_{i_2,i_3}\cdots (\rho(g_{r_0})V_\rho)_{i_{r_0},i_1}.
\]
Every unitary matrix entry has modulus $\le 1$ and depends only on $\mathbf{y}^{(-a)}$. Summing coefficient moduli and applying Cauchy--Schwarz twice ($\sum_j \sigma_{\rho,j} \le \sqrt{d_\rho}\|\widehat{S}(\rho)\|_F$, then over $\rho\in\widehat{G}$) yields
\[
\nu_{r_0}^{\C}(\one[g_1\cdots g_{r_0}\in S]) \;\le\; \frac{1}{|G|}\sum_{\rho\in\widehat{G}} d_\rho^{r_0}\sum_{j=1}^{d_\rho}\sigma_{\rho,j} \;\le\; \sqrt{|S|}\sqrt{\frac{1}{|G|}\sum_{\rho\in\widehat{G}} d_\rho^2\cdot d_\rho^{2r_0-2}} \;\le\; \sqrt{|S|}\, d_{\max}(G)^{r_0-1}.
\]

(3) Write $H := G/A$ ($|H| = D_0 \le D$) with coset representatives $\{s_t : t \in H\}$, conjugation automorphisms $\phi_t(\alpha) := s_t\alpha s_t^{-1} \in A$, and $2$-cocycle $s_{t_1}s_{t_2} = c(t_1,t_2)s_{t_1t_2}$. Decompose $g_a(\mathbf{y}^{(-a)}) = \alpha_a(\mathbf{y}^{(-a)}) s_{\tau_a(\mathbf{y}^{(-a)})}$ (with $\tau_a : (\{0,1\}^K)^{r_0-1} \to H$) and $S = \bigsqcup_{t\in H}(S_t\cdot s_t)$ ($\sum |S_t| = |S| \le \tau$). Pushing all $s_{\tau_a}$ right (using that $A$ is abelian so conjugation by $s_{t_1}\cdots s_{t_{a-1}}$ equals $\phi_{t_1\cdots t_{a-1}}$ independently of the cocycle factor), writing the abelian group $A$ additively from here on, and setting $\tilde{\alpha}_{a,\mathbf{t}} := \phi_{t_1\cdots t_{a-1}}\circ \alpha_a$ yields
\[
\one[g_1\cdots g_{r_0} \in S] \;=\; \sum_{t\in H}\sum_{\substack{\mathbf{t}\in H^{r_0} \\ t_1\cdots t_{r_0}=t}} \Bigl(\prod_{a=1}^{r_0}\one\bigl[\tau_a(\mathbf{y}^{(-a)}) = t_a\bigr]\Bigr)\,\one\!\Bigl[\sum_{a=1}^{r_0}\tilde{\alpha}_{a,\mathbf{t}}(\mathbf{y}^{(-a)}) \in S_t - C(\mathbf{t})\Bigr],
\]
where $C(\mathbf{t}) \in A$ is the accumulated cocycle constant of $\mathbf{t}$.
For each $\mathbf{t}$ with $S_t \neq \emptyset$, the finitely generated abelian subgroup $\Gamma \le A$ spanned by the finite image of $\tilde{\alpha}_{a,\mathbf{t}}$ and $S_t - C(\mathbf{t})$ decomposes as $\Gamma \cong \Z^s \oplus T$ ($T$ finite abelian); choosing an integer $M > \max\|\pi_{\Z^s}(u - v)\|_\infty$ over all $r_0$-fold sums $u$ of $\tilde{\alpha}_{a,\mathbf{t}}$ and all targets $v \in S_t - C(\mathbf{t})$ projects $\Gamma$ onto the finite abelian quotient $\overline{\Gamma} = (\Z/M\Z)^s \oplus T$ without sending any nonzero difference $u - v$ to~$0$, thereby preserving membership in $S_t - C(\mathbf{t})$. Applying Part~(2) to $\overline{\Gamma}$ ($d_{\max}(\overline{\Gamma}) = 1$) bounds each $\mathbf{t}$-summand by $\sqrt{|S_t|}$, so summing over the $D_0^{r_0-1}$ tuples $\mathbf{t}$ per $t \in H$ gives $\nu_{r_0}^{\C} \le D_0^{r_0-1}\sum_{t\in H}\sqrt{|S_t|} \le D^{r_0-1}\min(\tau,\sqrt{D\tau}) = \Lambda$.

(4) Expanding $E(z) = \sum_{\alpha\in\{0,1\}^{S_{\mathrm{grp}}}} E(\alpha)\prod_{\alpha_u=1} z_u\prod_{\alpha_u=0}(1-z_u)$ with $\nu_{r_0}^{\C}(z_u) \le \Lambda$ and $\nu_{r_0}^{\C}(1-z_u) \le \Lambda + 1$ gives $\nu_{r_0}^{\C}(E) \le (2\Lambda + 1)^{S_{\mathrm{grp}}}$, and a single sign-cell gives $(\Lambda+1)^{d_{\mathrm{grp}}}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:frege-space}(a)]
Assume $s_{\mathrm{ax}} w_0 \le D_{\mathrm{AD}}$. For $\alpha \in \mathcal{H}$, let $\mu_\alpha$ be uniform on $(\{0,1\}^{r_0 K})^N$ conditioned on $\GIP_{r_0,K}(\mathbf{y}_i) = \alpha(i)$ for $i \in \dom(\alpha)$. For any step $t$ and free block $i^* \notin \dom(\alpha)$, fixing all blocks $i \neq i^*$ restricts every global gate over $G_u \in \mathcal{G}_D$ to a single-block gate on block $i^*$ over the same $G_u$. By Lemma~\ref{lem:peter-weyl}(1)--(4), $|\E_{\mu_\alpha}[\one_{\Sat(\mathcal{D}_t)}(-1)^{\GIP_{r_0,K}(\mathbf{y}_{i^*})}]| \le (2\Lambda+1)^{S_{\mathrm{grp}}}(1-2^{-d})^{K/2^d} =: \varepsilon_0$. For $K \ge 2^d$, $\eta_0 := (1-2^{-d})^K \le e^{-1} < \frac{1}{2}$ gives $\frac{2}{1-\eta_0^2} < 3$ and $\eta_0 \le \varepsilon_0$; setting $p := \Pr_{\mu_\alpha}[\Sat(\mathcal{D}_t)]$, $\delta := \E_{\mu_\alpha}[\one_{\Sat(\mathcal{D}_t)}(-1)^{\GIP_{r_0,K}(\mathbf{y}_{i^*})}]$, and $q_b := \Pr_{\mu_\alpha}[\Sat(\mathcal{D}_t) \mid \GIP_{r_0,K}(\mathbf{y}_{i^*}) = b]$, exact Bayes conditioning gives $|q_b - p| \le |q_0 - q_1| = \frac{2}{1-\eta_0^2}|\delta - \eta_0 p| \le \frac{2(\varepsilon_0+\eta_0)}{1-\eta_0^2} < 6\varepsilon_0$ ($b \in \{0,1\}$). We now maintain $\alpha_t \in \mathcal{H}$ with $\dom(\alpha_t) = \blk(\mathcal{A}_t)$ (so $|\dom(\alpha_t)| \le s_{\mathrm{ax}} w_0 \le D_{\mathrm{AD}}$) and track $p_t := \Pr_{\mu_{\alpha_t}}[\Sat(\mathcal{D}_t)]$ from $p_0 = 1$ to $p_T = 0$. Because $\alpha_t \in \mathcal{H}$ covers $\blk(\mathcal{A}_t)$ and falsifies no base clause, every assignment in $\supp(\mu_{\alpha_t})$ satisfies $\mathcal{A}_t$; hence sound semantic inference ($\mathcal{A}_t \cup \mathcal{D}_t \models C_{\mathrm{new}}$) and derived-line erasure never decrease $p_t$. On axiom erasure or download, we first drop removed blocks from $\alpha_t$ (each drop from $\alpha$ to $\alpha'$ changes $p$ by $|q_b - p'| < 6\varepsilon_0$, by the single-block bound applied at $\alpha'$) and then extend $\alpha_t \in \mathcal{H}$ to any newly downloaded blocks (each extension changes $p$ by $< 6\varepsilon_0$). Since each of the $T_{\mathrm{dl}}$ downloads introduces at most $w_0$ blocks, there are at most $w_0 T_{\mathrm{dl}}$ extensions and at most $w_0 T_{\mathrm{dl}}$ drops, yielding $0 = p_T \ge 1 - 12 w_0 T_{\mathrm{dl}}\varepsilon_0$.

For a connected simple $3$-regular $\eta$-edge-expander $\Tseitin_2$ ($w_0 = 3, N = \frac{3}{2}|V| \ge 6$, where $|\partial(S)| \ge \eta|S|$ for every $|S| \le |V|/2$), every balanced cut $|V|/3 \le |S| \le 2|V|/3$ has $|\partial(S)| \ge \frac{\eta|V|}{3}$, so resolution width is at least $\frac{\eta |V|}{3} = \frac{2\eta N}{9}$ by Ben-Sasson--Wigderson~\cite{BW01}, giving an Atserias--Dalmau extendable family~\cite{AD08} with $D_{\mathrm{AD}} = \lceil\frac{2\eta N}{9}\rceil - 1 = \Omega(N)$; with $K = \lceil 4^{d+1}N\rceil$, $T_{\mathrm{dl}} \le 2^N$ gives $36\cdot 2^N e^{-4N} < 2^{-3N}$ (since $e^4 > 32$ and $2^6 = 64 > 36$), forcing $S_{\mathrm{grp}} > \frac{3N}{\log_2(2\Lambda+1)}$, whereas summing the $|V| = \frac{2}{3}N$ lifted vertex-parity polynomials in $\F_2[\mathbf{y}]$ via one running accumulator refutes $\Phi$ in degree $d+1$, line space~$3$, and $O(K N^2) = O_d(N^3)$ total monomial occurrences. Finally, for an arbitrary-size mixed-group decision-DAG refutation $\Pi$, walking root-to-leaf under $\mu = \Unif((\{0,1\}^{r_0 K})^N)$ and choosing at each internal node the outgoing branch maximizing conditional probability given the prefix sign-cell traces a path $\pi$ to a leaf $\ell$ whose path sign-cell $\mathcal{R}_\pi$ (the intersection of the $\le d_{\mathrm{grp}}$ gate outcomes along $\pi$, a subset of the inputs reaching $\ell$) obeys $\Pr_\mu[\mathcal{R}_\pi] \ge 2^{-d_{\mathrm{grp}}}$ and falsifies the leaf axiom. If leaf $\ell$ is labeled by a block-clause $C_\ell \circ \GIP_{r_0,K}$ (non-empty since $\bot \notin F$), picking $i^* \in \blk(C_\ell)$ makes $\GIP_{r_0,K}(\mathbf{y}_{i^*})$ constant on $\mathcal{R}_\pi$, so conditioning on all blocks $i \neq i^*$ and applying Lemma~\ref{lem:peter-weyl}(1),(4) gives $2^{-d_{\mathrm{grp}}} \le \Pr_\mu[\mathcal{R}_\pi] = \bigl|\E_\mu\bigl[\one_{\mathcal{R}_\pi}(-1)^{\GIP_{r_0,K}(\mathbf{y}_{i^*})}\bigr]\bigr| \le (\Lambda + 1)^{d_{\mathrm{grp}}} e^{-K/4^d}$; if leaf $\ell$ is labeled by a bundled vertex-parity axiom $P_v$ on $\Tseitin_2 \circ \GIP_{r_0,K}$, then $\prod_{e \ni v}(-1)^{\GIP_{r_0,K}(\mathbf{y}_e)} = (-1)^{1+\sigma(v)}$ identically on $\mathcal{R}_\pi$, so fixing one incident edge $e^* \ni v$ and conditioning on all blocks $i \neq e^*$ yields the same bound $2^{-d_{\mathrm{grp}}} \le \Pr_\mu[\mathcal{R}_\pi] = \bigl|\E_\mu\bigl[\one_{\mathcal{R}_\pi}\prod_{e \ni v}(-1)^{\GIP_{r_0,K}(\mathbf{y}_e)}\bigr]\bigr| \le (\Lambda + 1)^{d_{\mathrm{grp}}} e^{-K/4^d}$ by Lemma~\ref{lem:peter-weyl}. In both encodings, $d_{\mathrm{grp}} \ge \frac{K}{4^d\ln(2(\Lambda+1))}$.
\end{proof}

\subsection{Unbounded-Weight Halfspaces and Proof of Theorem~\ref{thm:frege-space}(b)}\label{subsec:unbounded-ltf}

Here $\IP_K(\mathbf{u}_i,\mathbf{v}_i) := \bigoplus_{j=1}^K u_{i,j} v_{i,j}$ on global player blocks $(\mathbf{u},\mathbf{v}) \in \{0,1\}^{KN} \times \{0,1\}^{KN}$; $\LTF_{W=\infty}$ denotes the class of all real-weight linear threshold predicates $\one[a^\top \mathbf{u} + b^\top \mathbf{v} \ge \theta]$ ($a,b \in \R^{KN}, \theta \in \R$); and $\mathrm{lin}_{\Z_q}$ denotes the class of modular linear congruences $\one[a^\top \mathbf{u} + b^\top \mathbf{v} \equiv c \pmod q]$ ($a,b \in \Z_q^{KN}, c \in \Z_q$). Fixing all blocks $i \neq i^*$ restricts each global gate to a single-block gate on $\{0,1\}^K \times \{0,1\}^K$ of the same class. Both real halfspaces and modular congruences admit small two-party randomized communication protocols (via Nisan~\cite{Nis93} and direct $\lceil\log_2 q\rceil$-bit transmission), placing lines built from them within the general low-communication length--space framework of Huynh--Nordstr\"om~\cite{HN12} and G\"o\"os--Pitassi~\cite{GooP18}; Theorem~\ref{thm:frege-space}(b) provides an explicit closed-form trade-off parameterized by axiom download count $T_{\mathrm{dl}}$ (allowing unlimited zero-download internal inferences) and Atserias--Dalmau extendability on expander $\Tseitin_2 \circ \IP_K$, separating these systems from degree-$2$, line-space-$3$ $\PC/\F_2$. Recall $B_{\mathrm{GT}}(K+1,\delta') := \lceil\log_2(K+2)\rceil(\lceil\log_2(\lceil\log_2(K+2)\rceil/\delta')\rceil + 1) + 1$.

\begin{lemma}[Unbounded-Weight Halfspace Discrepancy]\label{lem:ltf-lindsey}
For any $K \ge 1$ and $Q \ge 2$, the following single-block communication and discrepancy bounds hold.
\begin{enumerate}
  \item[\textup{(1)}] For every real halfspace $G(u,v) = \one[a^\top u + b^\top v \ge \theta]$ (with arbitrary $a,b \in \R^K$ and $\theta \in \R$) and every $\delta' \in (0,1)$, there is a public-coin two-party protocol $\mathcal{P}_G$ exchanging at most $B_{\mathrm{GT}}(K+1,\delta')$ bits with $\Pr_\omega[\mathcal{P}_G(u,v;\omega) \neq G(u,v)] \le \delta'$ for all $u,v \in \{0,1\}^K$.
  \item[\textup{(2)}] For any Boolean function $E : \{0,1\}^K \times \{0,1\}^K \to \{0,1\}$ of $S_{\LTF}$ real halfspaces and $S_{\mathrm{lin}}$ congruences mod $q \le Q$ and any $\varepsilon_0 \in (0,1)$, putting $B := B'_{\LTF} + S_{\mathrm{lin}}\lceil\log_2 Q\rceil$ where $B'_{\LTF} := 0$ if $S_{\LTF} = 0$ and $B'_{\LTF} := S_{\LTF} B_{\mathrm{GT}}(K+1, \frac{\varepsilon_0}{2S_{\LTF}})$ if $S_{\LTF} \ge 1$, we have
  \[
  \bigl|\E_{u,v}\bigl[E(u,v)(-1)^{\IP_K(u,v)}\bigr]\bigr| \;\le\; \frac{\varepsilon_0}{2}\one[S_{\LTF}\ge 1] + 2^{B - K/2}.
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Sort the distinct values $r_0 < r_1 < \dots < r_{M-1}$ ($M \le 2^K$) of $\{a^\top u : u \in \{0,1\}^K\}$. Alice maps $u$ to the rank $x(u) \in \{0,\dots,M-1\}$ with $a^\top u = r_{x(u)}$; Bob maps $v$ to the least $y(v) \in \{0,\dots,M-1\}$ with $r_{y(v)} + b^\top v \ge \theta$ (or $M$ if none exists). Then $G(u,v) = \one[x(u) \ge y(v)]$ reduces exactly to Greater-Than on $(K+1)$-bit integers. Binary search on the first differing bit takes $R = \lceil\log_2(K+2)\rceil$ rounds, with Alice sending $r = \lceil\log_2(R/\delta')\rceil$ public-coin inner products mod~$2$ and Bob replying $1$ bit per round, plus $1$ final bit from Alice (following Nisan~\cite{Nis93}), totaling $\le B_{\mathrm{GT}}(K+1,\delta')$ bits and error $\le \delta'$ by a union bound.

(2) Run Part~(1) with $\delta' = \frac{\varepsilon_0}{2S_{\LTF}}$ on each halfspace and have Alice send $a_j^\top u \bmod q_j$ in $\lceil\log_2 q_j\rceil \le \lceil\log_2 Q\rceil$ bits for each congruence. For each fixed coin tape $\omega$, the transcript partitions $\{0,1\}^K \times \{0,1\}^K$ into $\le 2^B$ rectangles, inside each of which Bob carves out one accepting sub-rectangle $A_\tau \times B_\tau^{(1)}$. By Lindsey's lemma~\cite{CG88} ($\|(-1)^{\IP_K}\|_{2\to 2} = 2^{K/2}$), each sub-rectangle contributes $\le 2^{-K/2}$, so summing over $\le 2^B$ rectangles and averaging over $\omega$ gives (2).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:frege-space}(b)]
Note first that $T_{\mathrm{dl}} \ge 1$ for any valid refutation (since $\mathcal{M}_0 = \emptyset$ and $\emptyset \not\models \bot$, so $\log_2(8w_0 T_{\mathrm{dl}})$ is well-defined). Suppose $s_{\mathrm{ax}} w_0 \le D_{\mathrm{AD}}$ and the stated inequality fails; clearly $S_{\LTF} + S_{\mathrm{lin}} \ge 1$ by $D_{\mathrm{AD}}$-extendability. Put $\varepsilon_0 := \frac{1}{4w_0 T_{\mathrm{dl}}} \le \frac{1}{4}$; then $2B + 2\log_2(2/\varepsilon_0) \le K$ implies both $2^{B - K/2} \le \frac{\varepsilon_0}{2}$ and $\eta_0 := 2^{-K} \le \frac{\varepsilon_0^2}{4} \le \frac{\varepsilon_0}{16} \le \frac{1}{64}$. By Lemma~\ref{lem:ltf-lindsey}(2), at every step the single-block discrepancy $\delta := \E_{\mu_\alpha}[\one_{\Sat(\mathcal{D}_t)}(-1)^{\IP_K(\mathbf{y}_{i^*})}]$ obeys $|\delta| \le \varepsilon_0$. Letting $p := \Pr_{\mu_\alpha}[\Sat(\mathcal{D}_t)]$ and $q_b := \Pr_{\mu_\alpha}[\Sat(\mathcal{D}_t) \mid \IP_K(\mathbf{y}_{i^*}) = b]$ (with $\Pr[\IP_K = b] = \frac{1 + (-1)^b\eta_0}{2}$), exact Bayes conditioning gives
\[
|q_b - p| \;=\; \frac{|\delta - \eta_0 p|}{1 + (-1)^b \eta_0} \;\le\; \frac{\varepsilon_0 + \eta_0}{1 - \eta_0} \;\le\; \frac{\varepsilon_0 + \varepsilon_0/16}{1 - 1/64} \;=\; \frac{68}{63}\,\varepsilon_0 \qquad (b \in \{0,1\}).
\]
Running the amortized Atserias--Dalmau density maintenance of Part~(a) (at most $2w_0 T_{\mathrm{dl}}$ total extensions and drops, with $2w_0 T_{\mathrm{dl}}\varepsilon_0 = \frac{1}{2}$) yields $p_T \ge 1 - 2w_0 T_{\mathrm{dl}}\cdot\frac{68}{63}\varepsilon_0 = \frac{29}{63} > 0$, contradicting $\bot \in \mathcal{D}_T$. On expander $\Tseitin_2 \circ \IP_K$ with $K = C N (\log N)^2$, $Q = N^b$, and $T_{\mathrm{dl}} \le N^{O(1)}$, if $S_{\LTF} \ge N$ the claimed bound holds trivially; otherwise $S_{\LTF} < N$ gives $B_{\mathrm{GT}}(K+1, \frac{1}{8w_0 S_{\LTF} T_{\mathrm{dl}}}) = O((\log N)^2)$, forcing $s_{\mathrm{ax}} = \Omega(N)$ or $S_{\LTF}(\log N)^2 + S_{\mathrm{lin}}\log N = \Omega(N(\log N)^2)$, whereas summing the $|V|$ degree-$2$ lifted vertex-parity polynomials in $\PC/\F_2$ refutes $\Phi$ in degree~$2$ and line space~$3$.
\end{proof}

\section{Degree Lower Bounds for Scalar and Matrix Positivity Certificates}\label{sec:matrix-putinar}

Here we bound from below the polynomial degree required by scalar and matrix positivity certificates, proving Theorem~\ref{thm:matrix-putinar}: first the short elementary Archimedean LICQ separation on $\Delta_n$ (Part~(a)), then a degree-$1$ change of variables (matrix square-root pullback, with zero degree inflation for Matrix-Putinar and at most a factor-$2$ inflation for Full Matrix-Schm\"udgen) yielding linear $m \times m$ degree lower bounds across $M$-fold products of any non-singleton compact spectrahedron, instantiated on KYP, LQR Riccati, and Fiedler spectrahedra (Part~(b), Figure~\ref{fig:matrix-pullback}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  font=\footnotesize,
  box/.style={draw=black!75, rounded corners=2pt, line width=0.55pt, align=center, execute at begin node=\centering, inner sep=4pt, minimum height=3.45cm},
  arr/.style={->, >=stealth, thick, draw=black!75}
]
\node[box, fill=priorK, text width=4.35cm] (dom) at (2.30, 0) {\textbf{$M$-Fold Product $\mathcal{X}^M$}\\[3pt]
$\mathcal{K}_{\mathrm{KYP}}(A,B)$ (Passive Control)\\
$\mathcal{R}_{\mathrm{Ric}}$ (LQR Riccati)\\
$\mathcal{F}_{\mathrm{Fied},d}(\mu)$ (Fiedler Graph)\\[3pt]
\scriptsize Two points $X^\pm \in \mathcal{X}$, $t_{\mathcal{X}}(X^\pm)=\pm 1$};

\node[box, fill=holdsK!45, text width=4.35cm] (pull) at (7.55, 0) {\textbf{Degree-$1$ Change of Variables $\Phi$}\\[3pt]
$\Phi(X_e) := \frac{1+z_e}{2}X^+ + \frac{1-z_e}{2}X^-$\\[3pt]
$G(\Phi(X_e)) \equiv \bigl(\frac{1+z_e}{2}S_+ + \frac{1-z_e}{2}S_-\bigr)^2$\\[3pt]
\scriptsize mod $z_e^2-1$ (endpoint roots $S_\pm \implies$ deg-$1$ factor)};

\node[box, fill=ruledNow!20, text width=4.45cm] (sos) at (12.85, 0) {\textbf{No Low-Degree Certificate}\\[3pt]
Trace collapses $m\times m$ proof\\
to scalar $\SoS$ on Grigoriev's\\
hard parity system\\[3pt]
\scriptsize \textbf{Result: $F_A \succeq \varepsilon I_m$ has NO deg-$2R$ proof}\\
\scriptsize Putinar: $R < \tfrac{\eta}{9}M$\\
\scriptsize Full Schm\"udgen: $R < \tfrac{\eta}{18}M$};

\draw[arr] (dom) -- (pull);
\draw[arr] (pull) -- (sos);
\end{tikzpicture}
\caption{\textbf{Degree-$1$ positive-semidefinite (PSD) square-root pullback for $m \times m$ Matrix-Putinar and Full Matrix-Schm\"udgen lower bounds on $M$-fold products $\mathcal{X}^M$.} Idea: let each matrix variable $X_e$ switch between two feasible points $X^\pm \in \mathcal{X}$ separated by an affine readout $t_{\mathcal{X}}(X^\pm) = \pm 1$. Modulo $z_e^2 - 1$, this degree-$1$ change of variables $\Phi$ turns every defining linear matrix inequality $G(X_e) \succeq 0$ into a square of a degree-$1$ matrix polynomial (using endpoint square roots $S_\pm := G(X^\pm)^{1/2}$). Taking the trace then converts any low-degree matrix certificate of $F_A \succeq \varepsilon I_m$ into a scalar sum-of-squares refutation of the Tseitin parity system on an $n$-vertex $3$-regular $\eta$-edge-expander ($M = \frac{3}{2}n$ edges, where $\eta$ is the graph's edge-expansion constant), which Grigoriev~\cite{Gri01a} proved cannot exist at low degree: this rules out degree-$2R$ certificates for $R < \frac{\eta}{9}M$ (Matrix-Putinar, zero degree inflation) and $R < \frac{\eta}{18}M$ (Full Matrix-Schm\"udgen, at most factor-$2$ inflation).}
\label{fig:matrix-pullback}
\end{figure}

\subsection{Proof of Theorem~\ref{thm:matrix-putinar}(a): Archimedean LICQ Separation on \texorpdfstring{$\Delta_n$}{Delta\_n}}\label{subsec:simplex-putinar}

Let $\Delta_n := \{x \in \R^n : g_1 := x_1 \ge 0,\dots, g_n := x_n \ge 0,\ g_{n+1} := 1 - \sum_{i=1}^n x_i \ge 0\}$ (satisfying LICQ at every boundary point, since any proper subset of $\{e_1,\dots,e_n, -\mathbf{1}\}$ is linearly independent). Denote Putinar's degree-$D$ quadratic module~\cite{Put93} by $M_D(\Delta_n) := \{\sigma_0 + \sum_{i=1}^{n+1}\sigma_i g_i : \sigma_j \in \Sigma[x],\ \deg(\sigma_0) \le D,\ \deg(\sigma_i g_i) \le D\}$, Schm\"udgen's degree-$D$ preordering~\cite{Sch91} by $T_D(\Delta_n) := \{\sum_{S \subseteq [n+1]}\sigma_S\prod_{i\in S} g_i : \sigma_S \in \Sigma[x],\ \deg(\sigma_S\prod_{i\in S}g_i) \le D\}$, and Krivine--Handelman's degree-$D$ cone~\cite{Kri64,Han88} by $K_D(\Delta_n) := \{\sum_{|\alpha| \le D} c_\alpha \prod_{i=1}^{n+1} g_i^{\alpha_i} : c_\alpha \ge 0\}$. Define the minimum certificate degrees $D_{\mathrm{Put}}(f;\Delta_n) := \inf\{D : f \in M_D(\Delta_n)\}$, $D_{\mathrm{Schm}}(f;\Delta_n) := \inf\{D : f \in T_D(\Delta_n)\}$, $D_{\mathrm{Kriv}}(f;\Delta_n) := \inf\{D : f \in K_D(\Delta_n)\}$, and the restricted unit-denominator Stengle Positivstellensatz degree~\cite{Ste74} by $D_{\mathrm{Sten}}(f;\Delta_n) := \inf\{D : \exists\, t_1 \in T_{D - \deg f}(\Delta_n),\, t_2 \in T_D(\Delta_n)\text{ with } f(1 + t_1) = t_2\}$.

\begin{proof}[Proof of Theorem~\ref{thm:matrix-putinar}(a)]
For each $i \in [n]$, $1 - x_i = g_{n+1} + \sum_{j \neq i} g_j \in M_1(\Delta_n)$ and $1 + x_i = 1^2 + g_i \in M_1(\Delta_n)$, so $1 - x_i^2 = \frac{1}{2}(1-x_i)^2(1+x_i) + \frac{1}{2}(1+x_i)^2(1-x_i) \in M_3(\Delta_n)$; summing yields $n - \|x\|_2^2 \in M_3(\Delta_n)$. Clearly $f_\varepsilon = \varepsilon \cdot 1^2 + g_1 g_2 \in K_2(\Delta_n) \subseteq T_2(\Delta_n)$ (and $f_\varepsilon(1 + 0) = f_\varepsilon \in T_2(\Delta_n)$), giving $D_{\mathrm{Kriv}} = D_{\mathrm{Schm}} = D_{\mathrm{Sten}} = 2$ for every $\varepsilon \ge 0$ (as $\deg f_\varepsilon = 2$ rules out degree $\le 1$).

Setting $x_3 = \dots = x_n = 0$ (write $x := x_1, y := x_2$) reduces any $M_D(\Delta_n)$ representation of $f_\varepsilon$ to
\[
x y + \varepsilon \;=\; \sigma_0(x,y) + \sigma_1(x,y) x + \sigma_2(x,y) y + \sigma_3(x,y)(1 - x - y), \qquad \sigma_j \in \Sigma[x,y].
\]
At $\varepsilon = 0$: restricting to $y=0, x \in [0,1]$ forces $\sigma_0(x,0) = \sigma_1(x,0) = \sigma_3(x,0) \equiv 0$, so $y^2 \mid \sigma_0,\sigma_1,\sigma_3$; symmetrically $x^2 \mid \sigma_0,\sigma_2,\sigma_3$. Every RHS term vanishes to order $\ge 3$ at $(0,0)$ while LHS $= xy$ has order~$2$, proving $D_{\mathrm{Put}}(x_1 x_2; \Delta_n) = \infty$.

For $\varepsilon \in (0, 1]$, put $r := \lfloor D/2\rfloor \ge 1$ and write $\sigma_0 = \sum q_\ell^2$, $\sigma_3 = \sum q_{3,\ell}^2$, $\sigma_1 = \sum s_\ell^2$, $\sigma_2 = \sum \tilde{s}_\ell^2$ (each polynomial of degree $\le r$), collecting them into vector polynomials $\mathbf{q} := (q_\ell)_\ell$, $\mathbf{q}_3 := (q_{3,\ell})_\ell$, and $\mathbf{s} := (s_\ell)_\ell$; below $\mathbf{u}$ denotes an arbitrary unit vector of matching dimension. Recall for any univariate degree-$\le m$ polynomial $p$: Markov's inequality $\|p'\|_{[a,b]} \le \frac{2m^2}{b-a}\|p\|_{[a,b]}$~\cite{Mar89} (iterating gives $\|p''\|_{[a,b]} \le \frac{4m^4}{(b-a)^2}\|p\|_{[a,b]}$); Bernstein's inequality $|p'(t)| \le \frac{m}{\sqrt{a^2-t^2}}\|p\|_{[-a,a]}$~\cite{Ber12}; and Chebyshev extrapolation $|p(t)| \le |T_m(\frac{2t-(a+b)}{b-a})|\|p\|_{[a,b]}$ for $t \notin (a,b)$ (with $T_m$ increasing on $[1,\infty)$)~\cite{Riv90}. For $\delta := \frac{1}{16r^2}$, $z_0 := \frac{1/2+\delta}{1/2-\delta} \le 1 + \frac{2}{7r^2} < 1 + \frac{1}{2r^2}$ gives $T_m(z_0) < \cosh(1) < 2$ for all $0 \le m \le r$. We bound each term of $1 = \partial_{xy}(xy + \varepsilon)|_{(0,0)}$:
\begin{itemize}
  \item \emph{Term 1 ($\sigma_0$):} On $y=0, x\in[0,1]$, $\sigma_0(x,0) \le \varepsilon$ (and symmetrically on $x=0$), so Markov gives $\|\mathbf{q}(0,0)\|_2 \le \sqrt{\varepsilon}$, $\|\partial_x\mathbf{q}\|_2, \|\partial_y\mathbf{q}\|_2 \le 2r^2\sqrt{\varepsilon}$, and $\|\partial_{xx}\mathbf{q}\|_2, \|\partial_{yy}\mathbf{q}\|_2 \le 4r^4\sqrt{\varepsilon}$ at $(0,0)$. On the diagonal $x=y=t \in [0,\frac{1}{2}]$, $h(t) := \langle\mathbf{u}, \mathbf{q}(t,t)\rangle$ obeys $|h(t)| \le t + \sqrt{\varepsilon}$; putting $w(t) := \frac{h(t)-h(0)}{t}$ ($\deg w \le r-1$), $|w(t)| \le 1 + 32r^2\sqrt{\varepsilon}$ on $[\delta, \frac{1}{2}]$, so Chebyshev extrapolation + Markov on $[0,\frac{1}{2}]$ give $|h''(0)| = 2|w'(0)| \le 16r^2(1 + 32r^2\sqrt{\varepsilon})$. Since $h''(0) = \langle\mathbf{u}, (\partial_{xx} + 2\partial_{xy} + \partial_{yy})\mathbf{q}(0,0)\rangle$, the triangle inequality gives $\|\partial_{xy}\mathbf{q}(0,0)\|_2 \le 8r^2 + 260r^4\sqrt{\varepsilon}$, and $\partial_{xy}\sigma_0 = 2\langle\mathbf{q}, \partial_{xy}\mathbf{q}\rangle + 2\langle\partial_x\mathbf{q}, \partial_y\mathbf{q}\rangle$ gives $|\partial_{xy}\sigma_0(0,0)| \le 16r^2\sqrt{\varepsilon} + 528r^4\varepsilon$.
  \item \emph{Term 2 ($\sigma_3(1-x-y)$):} Since $1 - x - y = 1$ at $(0,0)$, evaluating at $(0,0)$ gives $\sigma_3(0,0) \le \varepsilon$, so $\|\mathbf{q}_3(0,0)\|_2 \le \sqrt{\varepsilon}$. On $[0,\frac{1}{2}]\times\{0\}$, $1-x \ge \frac{1}{2} \implies \sigma_3(x,0) \le 2\varepsilon$, so Markov on $[0,\frac{1}{2}]$ gives $\|\partial_x\mathbf{q}_3\|_2, \|\partial_y\mathbf{q}_3\|_2 \le 4r^2\sqrt{2\varepsilon}$ and $\|\partial_{xx}\mathbf{q}_3\|_2, \|\partial_{yy}\mathbf{q}_3\|_2 \le 16r^4\sqrt{2\varepsilon}$ at $(0,0)$, whence $|\partial_x\sigma_3(0,0)|, |\partial_y\sigma_3(0,0)| \le 8\sqrt{2}\,r^2\varepsilon$. On the diagonal $t \in [0,\frac{1}{4}]$, setting $h_3(t) := \langle\mathbf{u}, \mathbf{q}_3(t,t)\rangle$ ($1 - 2t \ge \frac{1}{2} \implies |h_3(t)| \le \sqrt{2}(t + \sqrt{\varepsilon})$), putting $w_3(t) := (h_3(t) - h_3(0))/t$ on $[\delta_3,\frac{1}{4}]$ ($\delta_3 := \frac{1}{32r^2}$, same $z_0$) gives $|w_3(t)| \le \sqrt{2} + 32(\sqrt{2}+1)r^2\sqrt{\varepsilon}$; Chebyshev extrapolation ($<2$) and Markov on $[0,\frac{1}{4}]$ yield $|h_3''(0)| = 2|w_3'(0)| \le 32r^2(\sqrt{2} + 32(\sqrt{2}+1)r^2\sqrt{\varepsilon})$ and hence $|\partial_{xy}\sigma_3(0,0)| \le 32\sqrt{2}\,r^2\sqrt{\varepsilon} + (1024(\sqrt{2}+1) + 32\sqrt{2} + 64)r^4\varepsilon < 46r^2\sqrt{\varepsilon} + 2582r^4\varepsilon$. By $\partial_{xy}(\sigma_3(1-x-y))|_{(0,0)} = \partial_{xy}\sigma_3 - \partial_x\sigma_3 - \partial_y\sigma_3$ and $16\sqrt{2}\,r^2\varepsilon < 23 r^4\varepsilon$ ($r \ge 1$), we obtain $|\partial_{xy}(\sigma_3(1-x-y))(0,0)| \le 46r^2\sqrt{\varepsilon} + 2605r^4\varepsilon$.
  \item \emph{Terms 3 \& 4 ($\sigma_1 x$ and $\sigma_2 y$):} Evaluating $\partial_x$ at $(0,0)$ gives $\sigma_1(0,0) = \sigma_3(0,0) - \partial_x\sigma_0(0,0) - \partial_x\sigma_3(0,0) \le (1 + 4r^2 + 8\sqrt{2}\,r^2)\varepsilon \le 17r^2\varepsilon \implies \sqrt{\sigma_1(0,0)} \le 5r\sqrt{\varepsilon}$. For any $y \in [0,\frac{1}{2}]$ and $x \in [\delta,\frac{1}{2}]$ (so $x + y \le 1$), dividing $xy + \varepsilon \ge x\sigma_1(x,y)$ by $x \ge \delta$ gives $\sigma_1(x,y) \le y + 16r^2\varepsilon$, hence $|\langle\mathbf{u},\mathbf{s}(x,y)\rangle| \le \sqrt{y + 16r^2\varepsilon} \le \sqrt{y} + 4r\sqrt{\varepsilon}$; Chebyshev extrapolation in~$x$ (since $\deg_x s_\ell \le r$ and $T_r(z_0) < 2$) to $x=0$ gives $|g(y)| := |\langle\mathbf{u},\mathbf{s}(0,y)\rangle| \le 2(\sqrt{y} + 4r\sqrt{\varepsilon})$. Setting $y = t^2$ on $[-a,a]$ ($a := \frac{1}{\sqrt{2}}$), the odd polynomial $H(t) := \frac{g(t^2)-g(0)}{t}$ ($\deg H \le 2r-1$, $H(0)=0, H'(0)=g'(0)$) obeys $|H'(t)| \le 4r M$ on $|t| \le \frac{1}{2}$ by Bernstein ($M := \|H\|_{[-a,a]}$). If $M > 0$, then $H(0) = 0$ and the mean value theorem give $|H(t)| \le 4rM|t| \le \frac{1}{2}M$ for $|t| \le \frac{1}{8r}$, forcing $M$ to be attained at some $|t_*| \in (\frac{1}{8r}, a]$, whence $M = |H(t_*)| \le (2|t_*| + 8r\sqrt{\varepsilon} + 5r\sqrt{\varepsilon})/|t_*| < 2 + 104r^2\sqrt{\varepsilon}$ (trivially true if $M = 0$), and Bernstein at $t=0$ ($a^{-1} = \sqrt{2}$, $2\sqrt{2} < 3$) gives $|g'(0)| = |H'(0)| < 3r(2 + 104r^2\sqrt{\varepsilon})$. Thus $|\partial_{xy}(\sigma_1 x)(0,0)| = |\partial_y\sigma_1(0,0)| = 2|\langle\mathbf{s}(0,0),\partial_y\mathbf{s}(0,0)\rangle| \le 60r^2\sqrt{\varepsilon} + 3120r^4\varepsilon$, and identically for $\sigma_2 y$.
\end{itemize}
Summing all four terms yields $1 \le 182 r^2\sqrt{\varepsilon} + 9373 r^4\varepsilon$. Setting $u := r^2\sqrt{\varepsilon}$, $u = \frac{1}{250}$ gives $0.728 + 0.149968 < 1$, forcing $r^2\sqrt{\varepsilon} > \frac{1}{250}$ and $D \ge 2r > \frac{2}{\sqrt{250}\,\varepsilon^{1/4}} > \frac{1}{8\varepsilon^{1/4}}$.
\end{proof}

\subsection{\texorpdfstring{Degree-$1$}{Degree-1} PSD Pullback and Proof of Theorem~\ref{thm:matrix-putinar}(b)}\label{subsec:matrix-putinar-proof}

Write $\Sym_m(\R)_{++}$ (resp.\ $\Sym_d(\R)_+$) for the cone of $m \times m$ real symmetric positive definite (resp.\ $d \times d$ positive semidefinite) matrices. A graph $G_{\mathrm{exp}} = (V,E)$ is an (unnormalized) \emph{$\eta$-edge-expander} if $|\partial(S)| \ge \eta|S|$ for every $S \subseteq V$ with $|S| \le |V|/2$ (where $\partial(S)$ is the set of edges crossing between $S$ and $V \setminus S$), and an \emph{odd charge} is a map $\sigma : V \to \{0,1\}$ with $\sum_{v \in V}\sigma(v) \equiv 1 \pmod 2$.

Let $\mathcal{X} = \{X \in \R^p : G_a(X) \succeq 0\ (a \in [q])\}$ be a compact spectrahedron defined by affine-linear symmetric matrix inequalities $G_a(X) \in \Sym_{k_a}(\R)$ (including scalar linear inequalities as $k_a = 1$). On $\mathcal{X}^M$, a \emph{degree-$2R$ $m \times m$ Matrix-Putinar certificate}~\cite{Put93,SH06} (see Huang~\cite{Hua25} for complementary polynomial degree upper bounds for fixed Archimedean matrix constraints) of $F(\mathbf{X}) \succeq \varepsilon I_m$ is an identity
\[
F(\mathbf{X}) - \varepsilon I_m \;=\; \sum_\ell W_{0,\ell}(\mathbf{X})^\top W_{0,\ell}(\mathbf{X}) + \sum_{e=1}^M \sum_{a=1}^q \sum_\ell W_{e,a,\ell}(\mathbf{X})^\top \bigl(G_a(X_e) \otimes I_{r_{e,a,\ell}}\bigr) W_{e,a,\ell}(\mathbf{X})
\]
with matrix polynomials $W_{0,\ell}(\mathbf{X}) \in \R^{r_{0,\ell}\times m}[\mathbf{X}]$ ($r_{0,\ell} \ge 1$) of degree $\le R$ and $W_{e,a,\ell}(\mathbf{X}) \in \R^{(k_a r_{e,a,\ell})\times m}[\mathbf{X}]$ ($r_{e,a,\ell} \ge 1$) of degree $\le R - 1$ (since $\deg G_a = 1$, $2\deg W + 1 \le 2R \implies \deg W \le R - 1$). A \emph{degree-$2R$ Full Matrix-Schm\"udgen certificate}~\cite{Sch91,SH06} additionally allows arbitrary finite Kronecker products $\bigotimes_{j=1}^k G_{a_j}(X_{e_j}) \otimes I_r$ ($r \ge 1$) conjugated by $W \in \R^{(r\prod_{j=1}^k k_{a_j})\times m}[\mathbf{X}]$ with $2\deg W + k \le 2R$.

\begin{lemma}[General Spectrahedral Degree-$1$ PSD Pullback]\label{lem:spectrahedral-pullback}
Suppose a compact spectrahedron $\mathcal{X} = \{X : G_a(X) \succeq 0\ (a \in [q])\}$ admits an affine-linear readout $t_{\mathcal{X}} : \mathcal{X} \to [-1, 1]$ and two feasible points $X^+, X^- \in \mathcal{X}$ with $t_{\mathcal{X}}(X^\pm) = \pm 1$ (which holds for every compact spectrahedron containing at least two distinct points, by normalizing any separating linear functional to $[-1,1]$). Let $G_{\mathrm{exp}} = (V,E)$ be any connected simple $3$-regular $\eta$-edge-expander on even $n = |V| \ge 4$ vertices ($\frac{\eta}{3}n > 4$, $M = \frac{3}{2}n$) with odd charge $\sigma$, let $m \ge 1$, $\{A_v\}_{v\in V} \subset \Sym_m(\R)_{++}$ ($\lambda_{\min}(A_v) \ge \lambda_0 > 0$), and $\varepsilon > 0$. Then $F_A(\mathbf{X}) := \sum_{v\in V}(1 - (-1)^{\sigma(v)}\prod_{e\ni v} t_{\mathcal{X}}(X_e)) A_v$ satisfies:
\begin{enumerate}
  \item[\textup{(1)}] $F_A(\mathbf{X}) \succeq 2\lambda_0 I_m$ for all $\mathbf{X} \in \mathcal{X}^M$;
  \item[\textup{(2)}] no degree-$2R$ $m \times m$ Matrix-Putinar certificate of $F_A \succeq \varepsilon I_m$ exists on $\mathcal{X}^M$ for $1 \le R < \frac{\eta}{6}n$;
  \item[\textup{(3)}] no degree-$2R$ Full Matrix-Schm\"udgen certificate of $F_A \succeq \varepsilon I_m$ exists on $\mathcal{X}^M$ for $1 \le R < \frac{\eta}{12}n$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For any unit $u \in \R^m$, $u^\top F_A(\mathbf{X}) u$ is multilinear in $t_e = t_{\mathcal{X}}(X_e) \in [-1,1]$, so its minimum is attained at a corner $t \in \{\pm 1\}^M$. Since $\prod_{v\in V}\prod_{e\ni v} t_e = \prod_{e\in E} t_e^2 = +1$ while $\prod_{v\in V}(-1)^{\sigma(v)} = -1$, at least one vertex $v^*$ has $(-1)^{\sigma(v^*)}\prod_{e\ni v^*} t_e = -1$, giving $u^\top F_A(\mathbf{X}) u \ge 2 u^\top A_{v^*} u \ge 2\lambda_0$.

(2)--(3) Set $D := \max(2R, 4)$ (Putinar) or $D := \max(4R, 4)$ (Full Schm\"udgen), so $4 \le D < \frac{\eta}{3}n$ by hypothesis ($\frac{\eta}{3}n > 4$ and $2R < \frac{\eta}{3}n$, resp.\ $4R < \frac{\eta}{3}n$). Define the degree-$D$ truncated Tseitin ideal span in $\R[z_e : e \in E]$ by
\[
\mathcal{I}_{\mathrm{Ts}}^{(D)} \;:=\; \operatorname{span}_\R\Bigl(\bigl\{q\,(z_e^2 - 1) : \deg q \le D - 2\bigr\} \cup \bigl\{q\,\bigl(\prod_{e\ni v} z_e - (-1)^{\sigma(v)}\bigr) : \deg q \le D - 3\bigr\}\Bigr),
\]
and define the degree-$1$ segment pullback $\Phi(X_e) := \frac{1+z_e}{2} X^+ + \frac{1-z_e}{2} X^-$. For every $a \in [q]$, let $S_{a,\pm} := G_a(X^\pm)^{1/2} \succeq 0$. By affine-linearity of $t_{\mathcal{X}}$ and $G_a$, $\Phi(t_{\mathcal{X}}(X_e)) = z_e$ and
\begin{align*}
G_a(\Phi(X_e)) &\;=\; M_a(z_e)^2 + R_a(z_e), \\
M_a(z_e) &\;:=\; \frac{1+z_e}{2} S_{a,+} + \frac{1-z_e}{2} S_{a,-}, \qquad R_a(z_e) \;:=\; \frac{1 - z_e^2}{4}(S_{a,+} - S_{a,-})^2.
\end{align*}
Since $\deg(1 - (-1)^{\sigma(v)}\prod_{e\ni v} z_e) = 3 < 4 \le D$, we have $\Tr(\Phi(F_A)) \in \mathcal{I}_{\mathrm{Ts}}^{(D)}$. Pull back a degree-$2R$ Matrix-Putinar certificate via $\Phi$ and take $\Tr(\cdot)$ (collapsing the $m \times m$ matrix identity to a scalar one): every term $\Tr(W^\top((M_a^2 + R_a)\otimes I_r)W)$ decomposes into a scalar sum of squares $\Tr(((M_a\otimes I_r)W)^\top((M_a\otimes I_r)W))$ of degree $\le 2(\deg W + 1) \le 2R \le D$ (zero degree inflation) plus a multiple of $1 - z_e^2$ of total degree $\le 2\deg W + 2 \le 2R \le D$. For Full Matrix-Schm\"udgen, write $G_j := M_{a_j}(z_{e_j})^2 + R_{a_j}(z_{e_j}) = G_{a_j}(\Phi(X_{e_j}))$ (degree~$1$); the telescoping Kronecker identity
\[
\bigotimes_{j=1}^k (M_{a_j}^2 + R_{a_j}) - \bigotimes_{j=1}^k M_{a_j}^2 \;=\; \sum_{j=1}^k \Bigl(\bigotimes_{i=1}^{j-1} M_{a_i}^2\Bigr) \otimes R_{a_j} \otimes \Bigl(\bigotimes_{i=j+1}^k G_i\Bigr)
\]
decomposes each $k$-fold Kronecker term $W^\top((\bigotimes_{j=1}^k G_j)\otimes I_r)W$ ($2\deg W + k \le 2R$) into a leading square of degree $\le 2(\deg W + k) \le 2R + k \le 4R \le D$ (at most a factor-$2$ degree inflation) plus multiples of $1 - z_{e_j}^2$ of total degree $\le 2\deg W + 2(j-1) + 2 + (k-j) = 2\deg W + k + j \le 4R \le D$. Thus $\Tr(\Phi(F_A)) - \varepsilon m - \Sigma_{\SoS} \in \mathcal{I}_{\mathrm{Ts}}^{(D)}$ for a scalar sum of squares $\Sigma_{\SoS}$ of degree $\le D$; subtracting $\Tr(\Phi(F_A)) \in \mathcal{I}_{\mathrm{Ts}}^{(D)}$ yields $-\varepsilon m - \Sigma_{\SoS} \in \mathcal{I}_{\mathrm{Ts}}^{(D)}$.

Following Grigoriev~\cite{Gri01a}, we construct the degree-$D$ coboundary pseudo-expectation $\tilde{\E}$ directly on $\R[z]_{\le D}$: first reduce every monomial modulo $z_e^2 - 1$ to a multilinear monomial $z_S := \prod_{e\in S} z_e$ ($|S| \le D$, so $\tilde{\E}[q(z_e^2 - 1)] = 0$ identically for all $\deg q \le D - 2$), and define $\tilde{\E}[z_S] := (-1)^{\sigma(U)}$ if $S = \partial(U)$ for some $U \subseteq V$ (unique by connectedness) of size $|U| \le D/\eta < n/3$, and $0$ otherwise. For any monomial $z_T$ with $|T| \le D - 3$ and any vertex $v \in V$ (writing $\partial(\{v\}) = \{e \in E : e \ni v\}$), note that $T = \partial(U)$ with $|U| \le D/\eta < n/3$ iff $T \triangle \partial(\{v\}) = \partial(U \triangle \{v\})$ with $|U \triangle \{v\}| \le D/\eta < n/3$ (indeed, $|\partial(U \triangle \{v\})| = |T \triangle \partial(\{v\})| \le D$ forces either $|U \triangle \{v\}| \le D/\eta$ or $|V \setminus (U \triangle \{v\})| \le D/\eta$ by $\eta$-edge-expansion, and the latter is impossible because $|U \triangle \{v\}| \le D/\eta + 1 < n/3 + 1 < n - D/\eta$ for $n > 4$, which follows automatically from $\eta \le 3$ on a $3$-regular graph and $\frac{\eta}{3}n > 4$); since $\sigma(U \triangle \{v\}) \equiv \sigma(U) + \sigma(v) \pmod 2$, this gives $\tilde{\E}[z_T(\prod_{e\ni v} z_e - (-1)^{\sigma(v)})] = 0$, so $\tilde{\E}$ vanishes identically on $\mathcal{I}_{\mathrm{Ts}}^{(D)}$. Moreover, on edge subsets $S \subseteq E$ of size $\le D/2$, declaring $S_1 \sim S_2$ iff $S_1 \triangle S_2 = \partial(U)$ with $|U| \le D/\eta < n/3$ defines an equivalence relation: if $S_1 \triangle S_2 = \partial(U_{12})$ and $S_2 \triangle S_3 = \partial(U_{23})$, then $|U_{12} \triangle U_{23}| \le 2D/\eta < 2n/3 < n - D/\eta$ while $|\partial(U_{12} \triangle U_{23})| = |S_1 \triangle S_3| \le D$, forcing $|U_{12} \triangle U_{23}| \le D/\eta < n/3$. Choosing a representative $S_0$ in each equivalence class $\mathcal{C}$ and setting $\epsilon(S) := (-1)^{\sigma(U_S)}$ ($S \triangle S_0 = \partial(U_S)$, $|U_S| < n/3$) gives $\tilde{\E}[z_{S_1} z_{S_2}] = \epsilon(S_1)\epsilon(S_2)$ on $\mathcal{C} \times \mathcal{C}$ and $0$ across distinct classes, so the moment matrix is block-diagonal with rank-$1$ PSD blocks $\epsilon\epsilon^\top \succeq 0$. Evaluating $\tilde{\E}$ on $-\varepsilon m - \Sigma_{\SoS} \in \mathcal{I}_{\mathrm{Ts}}^{(D)}$ yields $-\varepsilon m = \tilde{\E}[\Sigma_{\SoS}] \ge 0$, contradicting $\varepsilon > 0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:matrix-putinar}(b)]
By Lemma~\ref{lem:spectrahedral-pullback}, the general statement holds immediately, and it suffices to verify compactness, $t_{\mathcal{X}}(\mathcal{X}) \subseteq [-1, 1]$, and explicit feasible endpoints $X^\pm \in \mathcal{X}$ with $t_{\mathcal{X}}(X^\pm) = \pm 1$ for the three named control and spectral domains:
\begin{enumerate}
  \item \emph{KYP passive control $\mathcal{K}_{\mathrm{KYP}}(A,B)$~\cite{Yak62,Kal63,BEFB94}:} Defined on $(P,C,D) \in \Sym_d(\R) \times \R^{r\times d} \times \Sym_r(\R)$ by $P \succeq 0$, $1 - \Tr(P) \ge 0$, $I_r - D \succeq 0$, and $G_{\mathrm{KYP}}(P,C,D) := \bigl(\begin{smallmatrix} -(A^\top P + PA) & PB - C^\top \\ B^\top P - C & D + D^\top \end{smallmatrix}\bigr) \succeq 0$ ($A + A^\top \preceq -2\alpha I_d$, $\alpha > 0$). Here $0 \preceq P$ and $\Tr(P) \le 1$ give $\|P\|_F \le 1$; the $(2,2)$ block $D + D^\top = 2D \succeq 0$ together with $I_r - D \succeq 0$ gives $0 \preceq D \preceq I_r$, hence $\|D\|_F \le \sqrt{r}$ and $D_{1,1} \in [0,1]$; and $2\times 2$ block PSD Cauchy--Schwarz on $G_{\mathrm{KYP}} \succeq 0$ yields $\|PB - C^\top\|_F^2 \le \Tr(-(A^\top P+PA))\Tr(2D) \le 4r\|A\|_F$, proving compactness. With $t_{\mathrm{KYP}}(P,C,D) := 2D_{1,1} - 1 \in [-1,1]$, the points $X^+ := (0,0,I_r)$ ($G_{\mathrm{KYP}}(X^+) = \operatorname{diag}(0, 2I_r) \succeq 0$) and $X^- := (\frac{1}{d}I_d, \frac{1}{d}B^\top, 0)$ ($G_{\mathrm{KYP}}(X^-) = \operatorname{diag}(-\frac{1}{d}(A^\top + A), 0) \succeq 0$) are feasible with $t_{\mathrm{KYP}}(X^\pm) = \pm 1$.
  \item \emph{Discrete-time LQR algebraic Riccati $\mathcal{R}_{\mathrm{Ric}}(A,B,Q,R_0)$~\cite{Lan95,BEFB94}:} Defined on $P \in \Sym_d(\R)$ by $P \succeq 0$ and $G_{\mathrm{Ric}}(P) := \bigl(\begin{smallmatrix} A^\top P A - P + Q & A^\top P B \\ B^\top P A & R_0 + B^\top P B \end{smallmatrix}\bigr) \succeq 0$ ($\|A\|_2 = \rho_0 < 1$, $Q, R_0 \succ 0$). The $(1,1)$ block gives $P - A^\top P A \preceq Q$; iterating yields $0 \preceq P \preceq P_{\max} := \sum_{k=0}^\infty (A^\top)^k Q A^k \preceq \frac{\|Q\|_2}{1-\rho_0^2} I_d$, so $\mathcal{R}_{\mathrm{Ric}}$ is naturally compact with no artificial trace bound. The Riccati operator $\mathcal{R}(P) := Q + A^\top P A - A^\top P B(R_0 + B^\top P B)^{-1} B^\top P A = \min_K (Q + K^\top R_0 K + (A+BK)^\top P(A+BK))$ is monotone on $\Sym_d(\R)_+$ and bounded above by $Q + A^\top P A$, so $P_0 := 0$, $P_{t+1} := \mathcal{R}(P_t)$ converges monotonically to an SPD fixed point $P_* = \mathcal{R}(P_*) \succeq Q \succ 0$. Setting $K_* := -(R_0+B^\top P_* B)^{-1} B^\top P_* A$ and $A_* := A + BK_*$ gives $A_*^\top P_* A_* \preceq P_* - Q \prec P_*$, so $\rho(A_*) < 1$. By Schur complement, every $P \in \mathcal{R}_{\mathrm{Ric}}$ obeys $P \preceq \mathcal{R}(P) \preceq Q + K_*^\top R_0 K_* + A_*^\top P A_*$, so $P - P_* \preceq (A_*^\top)^k(P - P_*)A_*^k \to 0$, proving $0 \preceq P \preceq P_*$. Hence $t_{\mathrm{Ric}}(P) := \frac{2}{\Tr(P_*)}\Tr(P) - 1 \in [-1,1]$ attains $\pm 1$ on the feasible points $P^+ := P_*$ and $P^- := 0$.
  \item \emph{Fiedler algebraic connectivity $\mathcal{F}_{\mathrm{Fied},d}(\mu)$~\cite{Fie73,GBS08}:} Defined on $w \in [0,1]^{\binom{d}{2}}$ ($d \ge 3$, $\mu \in (0, d-2]$) by $G_{\mathrm{Fied}}(w) := L(w) + \frac{\mu}{d} J_d - \mu I_d \succeq 0$, where $L(w) = \sum_{i<j} w_{i,j}(e_i - e_j)(e_i - e_j)^\top$. Compactness is immediate; since $G_{\mathrm{Fied}}(w)\mathbf{1} = 0$ and $J_d = 0$ on $\mathbf{1}^\perp$, feasibility is equivalent to $\lambda_2(L(w)) \ge \mu$, and both $w^+ := \mathbf{1}$ ($\lambda_2 = d > \mu$) and $w^- := \mathbf{1} - e_{1,2}$ ($\lambda_2 = d - 2 \ge \mu$) are feasible with $t_{\mathrm{Fied}}(w) := 2w_{1,2} - 1 \in [-1,1]$ attaining $\pm 1$. \qedhere
\end{enumerate}
\end{proof}

\section{Classical versus Quantum Sum-of-Squares Certificates}\label{sec:ncsos}

Here we compare classical (commuting) and quantum (non-commuting) sum-of-squares certificates for two infinite families of Bell inequalities, proving Theorem~\ref{thm:ncsos-phases} (Figure~\ref{fig:ncsos-phases}). Given two graphs $G, H$, their \emph{Cartesian product} $G \square H$ has vertex set $V(G)\times V(H)$ with $(u,w)$ adjacent to $(u',w')$ iff either $u = u'$ and $\{w,w'\} \in E(H)$, or $w = w'$ and $\{u,u'\} \in E(G)$. Let $\mathcal{A}_n := \R\langle A_1,\dots,A_n, B_1,\dots,B_n\rangle$ be the free associative $*$-algebra on Hermitian generators ($A_u^* = A_u, B_v^* = B_v$), with commutator $[A_u, B_v] := A_u B_v - B_v A_u$, bipartite Bell ideal $\mathcal{I}_{\mathrm{Bell},n} := \langle A_u^2 - 1,\, B_v^2 - 1,\, [A_u, B_v]\rangle \subset \mathcal{A}_n$, and commutative counterpart $\mathcal{I}_{\mathrm{Bell},n}^{\mathrm{comm}} := \langle A_u^2 - 1,\, B_v^2 - 1\rangle \subset \R[\mathbf{A},\mathbf{B}]$. On a graph $H = (V,E)$ with $|V| = n$ and Laplacian $L(H)$, the bipartite XOR Bell operator is $\mathcal{B}_{L(H)} := \mathbf{A}^\top L(H)\mathbf{B} = \sum_{\{u,v\}\in E}(A_u - A_v)(B_u - B_v)$. Denote by $d_{\NCSoS}(\gamma)$ (resp.\ $d_{\SoS}(\gamma)$) the minimum even integer $2r$ such that $\gamma I - \mathcal{B}_{L(H)} \equiv \sum_t p_t^* p_t$ modulo $\mathcal{I}_{\mathrm{Bell},n}$ (resp.\ $\mathcal{I}_{\mathrm{Bell},n}^{\mathrm{comm}}$) with $\deg(p_t) \le r$, or $\infty$ if no such sum of squares exists. Since $L(H) \succeq 0$, Cauchy--Schwarz gives $x^\top L(H) y \le \frac{1}{2}(x^\top L(H) x + y^\top L(H) y)$ for all $x, y \in \{\pm 1\}^n$ (with equality at $x = y$), so $\beta_C = \max_{x,y\in\{\pm 1\}^n} x^\top L(H) y = 4\MaxCut(H)$. Note that in Part~(a) below, connectedness of $C_{2m+1}\square Q_d$ is essential (as $2^d$ disjoint copies of $C_{2m+1}$ trivially yield an additive gap $\Omega(2^d)$), while the relative gap $(\beta_Q - \beta_C)/\beta_C = \Theta(1/(d m))$ tends to~$0$. We first record two short algebraic identities.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  font=\scriptsize,
  seg/.style={draw=black!80, line width=0.55pt, align=center, execute at begin node=\centering, minimum height=1.14cm, inner sep=3pt, anchor=west}
]
\node[font=\footnotesize\bfseries, anchor=west] at (0, 2.38) {(a) Connected family $\mathcal{B}_{L(C_{2m+1}\square Q_d)}$ ($n = 2^d(2m+1)$ vertices): additive gap $\beta_Q - \beta_C \ge 2^d$};
\node[seg, fill=ruledBefore, text width=2.70cm] at (0.00, 1.35) {\textbf{Regime 1}\\$\gamma < \beta_C$\\No certificate};
\node[seg, fill=holdsK!65, text width=7.25cm] at (2.95, 1.35) {\textbf{Regime 2 (width $\ge 2^d = \Theta(n/m)$):}\; $\gamma \in [\beta_C,\, \beta_Q)$\\$\NCSoS = \infty$ (no quantum proof)\; vs.\; \textbf{exact $d_{\SoS} = 4$}\\(alternating-chord odd-cycle $\SoS_4$)};
\node[seg, fill=priorK, text width=4.05cm] at (10.45, 1.35) {\textbf{Regime 3:}\; $\gamma \ge \beta_Q$\\$\NCSoS = \SoS = 2$\\(zero-commutator $\NCSoS_2$)};
\draw[thick] (2.93, 0.77) -- (2.93, 0.63);
\draw[thick] (10.43, 0.77) -- (10.43, 0.63);
\node[font=\scriptsize, anchor=north] at (2.93, 0.62) {$\beta_C = 2^d(2d(2m+1)+8m)$};
\node[font=\scriptsize, anchor=north] at (9.65, 0.62) {$\beta_Q = 2^d(2m+1)(2d+2+2\cos\tfrac{\pi}{2m+1})$};
\draw[->, >=stealth, thick] (13.45, 0.28) -- (14.70, 0.28) node[midway, below, font=\scriptsize] {$\gamma$ grows};

\node[font=\footnotesize\bfseries, anchor=west] at (0, -0.58) {(b) Four-regime family $\mathcal{B}_{L(C_{2m+1}\square K_{2s+1})}$ ($m \ge 1, s \ge 2$): classical degree $2s+2 \to 4 \to 2$};
\node[seg, fill=ruledBefore, text width=2.20cm] at (0.00, -1.60) {\textbf{Regime 1}\\$\gamma < \beta_C$\\No certificate};
\node[seg, fill=holdsK!85, text width=4.20cm] at (2.45, -1.60) {\textbf{Regime 2} (width $2m+1$)\\$\NCSoS = \infty$ vs.\ \textbf{$d_{\SoS} = 2s+2$}\\(knapsack $\SoS_{2s+2}$)};
\node[seg, fill=holdsK!45, text width=4.15cm] at (6.90, -1.60) {\textbf{Regime 3} (width $\ge 2s+1$)\\$\NCSoS = \infty$ vs.\ \textbf{$d_{\SoS} = 4$}\\(odd-cycle $\SoS_4$)};
\node[seg, fill=priorK, text width=3.20cm] at (11.30, -1.60) {\textbf{Regime 4:}\; $\gamma \ge \beta_Q$\\$\NCSoS = \SoS = 2$\\(zero-commutator)};
\draw[thick] (2.43, -2.18) -- (2.43, -2.32);
\draw[thick] (6.88, -2.18) -- (6.88, -2.32);
\draw[thick] (11.28, -2.18) -- (11.28, -2.32);
\node[font=\scriptsize, anchor=north] at (2.43, -2.33) {$\beta_C$};
\node[font=\scriptsize, anchor=north] at (6.88, -2.33) {$\beta_* = \beta_C + 2m + 1$};
\node[font=\scriptsize, anchor=north] at (11.28, -2.33) {$\beta_Q$};
\draw[->, >=stealth, thick] (12.85, -2.50) -- (14.70, -2.50) node[midway, below, font=\scriptsize] {$\gamma$ grows};
\end{tikzpicture}
\caption{\textbf{Complete non-commutative ($\NCSoS$) versus commutative ($\SoS$) sum-of-squares phase diagrams (Theorem~\ref{thm:ncsos-phases}).} Here $\gamma$ is the proposed upper bound being certified on the Bell operator $\mathcal{B}_L$, $\beta_C$ is the classical maximum score, and $\beta_Q$ is the quantum maximum score. Each box gives the smallest degree of a sum-of-squares proof of $\gamma I - \mathcal{B}_L \ge 0$: $d_{\SoS}$ for classical (commuting) variables and $\NCSoS$ for quantum (non-commuting) variables; $\infty$ means that no proof of any degree exists, and \emph{No certificate} means $\gamma < \beta_C$ is below even the classical maximum. Every $\gamma \in \R$ is classified: (a)~on $n = 2^d(2m+1)$ vertices, $\mathcal{B}_{L(C_{2m+1}\square Q_d)}$ has additive separation $\beta_Q - \beta_C \ge 2^d = \Theta(n/m)$ with $\NCSoS = \infty$ versus exact $d_{\SoS} = 4$; (b)~$\mathcal{B}_{L(C_{2m+1}\square K_{2s+1})}$ steps through four exact regimes ($d_{\SoS} = 2s+2 \to 4 \to 2$).}
\label{fig:ncsos-phases}
\end{figure}

\begin{lemma}[$\SoS_2 \to \NCSoS_2$ Lift and Odd-Cycle $\SoS_4$ Triangulation]\label{lem:ncsos-helpers}
The following two algebraic reductions hold for all graphs and odd cycles.
\begin{enumerate}
  \item[\textup{(1)}] For any graph $H$ on $n$ vertices and any $\gamma \in \R$, if $\gamma - \mathcal{B}_{L(H)}$ admits a commutative degree-$2$ $\SoS$ certificate modulo $\mathcal{I}_{\mathrm{Bell},n}^{\mathrm{comm}}$, then it admits a non-commutative degree-$2$ $\NCSoS_2$ certificate modulo $\mathcal{I}_{\mathrm{Bell},n}$ (recovering for Laplacian XOR operators the classical XOR-game equivalence of Tsirelson~\cite{Tsi87} and Wehner~\cite{Weh06}; hence $\gamma < \beta_Q \implies d_{\SoS}(\gamma) \ge 4$).
  \item[\textup{(2)}] For every integer $m \ge 1$ and commuting variables $x_0,\dots,x_{2m}$ modulo $\langle x_k^2 - 1\rangle$ (indices mod $2m+1$), we have the exact $(2m-1)$-square $\SoS_4$ identity
  \[
  \sum_{k=0}^{2m}\bigl(1 + x_k x_{k+1}\bigr) - 2 \;\equiv\; \frac{1}{4}\sum_{k=1}^{2m-1}\Bigl(\bigl(x_0 + (-1)^{k-1} x_k\bigr)\bigl(x_k + x_{k+1}\bigr)\Bigr)^2 \pmod{\langle x_k^2 - 1\rangle}.
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Write $\gamma - \mathcal{B}_{L(H)} \equiv \sum_t (c_t + \mathbf{u}_t^\top \mathbf{A} + \mathbf{v}_t^\top \mathbf{B})^2 \pmod{\mathcal{I}_{\mathrm{Bell},n}^{\mathrm{comm}}}$. By linear independence of $\{1, A_i, B_j, A_i B_j, A_i A_{i'}, B_j B_{j'}\}$ ($i < i', j < j'$) on $\{\pm 1\}^{2n}$, the absence of same-side off-diagonal terms in $\gamma - \mathcal{B}_{L(H)}$ forces $\sum_t u_{t,i} u_{t,i'} = \sum_t v_{t,j} v_{t,j'} = 0$ for all $i \neq i'$ and $j \neq j'$. Expanding the exact same squares in the non-commutative quotient $\mathcal{A}_n / \mathcal{I}_{\mathrm{Bell},n}$ therefore cancels every off-diagonal product $A_i A_{i'}$ and $B_j B_{j'}$ identically without using $[A_i, A_{i'}]$ or $[B_j, B_{j'}]$, giving a valid $\NCSoS_2$ certificate.

(2) Define alternating chords $c_k := (-1)^{k-1} x_0 x_k$ ($1 \le k \le 2m$), so $c_1 = x_0 x_1$, $c_{2m} = -x_0 x_{2m}$, and $c_{k+1} = -c_k x_k x_{k+1}$ modulo $x_k^2 - 1$. For each $1 \le k \le 2m-1$,
\[
1 + c_k + x_k x_{k+1} - c_{k+1} \;=\; (1 + c_k)(1 + x_k x_{k+1}) \;\equiv\; \frac{1}{4}\Bigl(\bigl(x_0 + (-1)^{k-1} x_k\bigr)\bigl(x_k + x_{k+1}\bigr)\Bigr)^2 \pmod{\langle x_j^2 - 1\rangle}.
\]
Summing $k = 1,\dots,2m-1$ telescopes $\sum_{k=1}^{2m-1}(c_k - c_{k+1}) = c_1 - c_{2m} = x_0 x_1 + x_{2m} x_0$, yielding $(2m-1) + \sum_{k=0}^{2m} x_k x_{k+1} = \sum_{k=0}^{2m}(1 + x_k x_{k+1}) - 2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ncsos-phases}(a)]
The Laplacian $L := L(C_{2m+1} \square Q_d) = L(C_{2m+1})\otimes I_{2^d} + I_{2m+1}\otimes L(Q_d)$ ($n = 2^d(2m+1)$) has eigenvalues $(2 - 2\cos\frac{2\pi j}{2m+1}) + 2r$ ($0 \le j \le 2m$, $0 \le r \le d$, multiplicity $\binom{d}{r}$), with $\mu_0 = 0$ (multiplicity~$1$) and maximum $\mu_{\max} = 2d + 2 + 2\cos\frac{\pi}{2m+1}$ on eigenspace $J_{\max}$ of multiplicity~$2$.

\emph{Quantum maximum $\beta_Q$ and Regime~3 ($\gamma \ge \beta_Q$):} In a real orthonormal eigenbasis $\{u_a\}_{a=0}^{n-1}$ of $L$ ($X_a := u_a^\top \mathbf{A}, Y_a := u_a^\top \mathbf{B}$, $[X_a, Y_a] = 0$), the exact $(n - 1) + 2(n - 2) = 3n - 5$ square zero-commutator $\NCSoS_2$ identity (plus $(\sqrt{\gamma - \beta_Q})^2$ for $\gamma > \beta_Q$)
\[
n\mu_{\max} I - \mathcal{B}_L \;\equiv\; \sum_{a \neq 0}\frac{\mu_a}{2}(X_a - Y_a)^2 + \sum_{a \notin J_{\max}}\frac{\mu_{\max} - \mu_a}{2}(X_a^2 + Y_a^2) \pmod{\mathcal{I}_{\mathrm{Bell},n}}
\]
proves $\beta_Q \le n\mu_{\max}$ and $\NCSoS = \SoS = 2$ for $\gamma \ge n\mu_{\max}$ (since $\sum_a X_a^2 = \sum_u A_u^2 \equiv nI$ and $\sum_a Y_a^2 \equiv nI$ by orthogonality of $\{u_a\}$, requiring no $[A_u, A_{u'}]$ or $[B_v, B_{v'}]$ commutators). Conversely, setting $\theta := \frac{2\pi m}{2m+1}$ and $|y| := \sum_{i=1}^d y_i$, the $1$-qubit-per-party observables $A_{(k,y)} = B_{(k,y)} := (-1)^{|y|}(\cos(\theta k)\sigma_X + \sin(\theta k)\sigma_Z)$ on $|\Phi^+\rangle = \frac{|00\rangle + |11\rangle}{\sqrt{2}}$ satisfy $\langle\Phi^+|\sigma_X\otimes\sigma_X|\Phi^+\rangle = \langle\Phi^+|\sigma_Z\otimes\sigma_Z|\Phi^+\rangle = 1$ and $\langle\Phi^+|\sigma_X\otimes\sigma_Z|\Phi^+\rangle = 0$, hence $\langle\Phi^+|A_{(k,y)}\otimes B_{(k',y')}|\Phi^+\rangle = (-1)^{|y|+|y'|}\cos(\theta(k-k'))$ and $\langle\mathcal{B}_L\rangle = n\mu_{\max} = \beta_Q$, proving $\NCSoS = \infty$ for all $\gamma < \beta_Q$.

\emph{Classical maximum $\beta_C$, additive gap, and Regime~2 ($\gamma \in [\beta_C, \beta_Q)$):} Partitioning $E(C_{2m+1}\square Q_d)$ into $2m+1$ bipartite hypercubes $Q_d$ (having $\MaxCut(Q_d) = d\cdot 2^{d-1}$) and $2^d$ odd cycles $C_{2m+1}$ (having $\MaxCut(C_{2m+1}) = 2m$) gives $\MaxCut \le (2m+1)d 2^{d-1} + 2m 2^d$, attained by $x_{(k,y)} := (-1)^{k + |y|}$, so $\beta_C = 4\MaxCut = 2^d(2d(2m+1) + 8m)$. Direct subtraction yields
\[
\beta_Q - \beta_C \;=\; 2^d\Bigl[4 - 2(2m+1)\Bigl(1 - \cos\frac{\pi}{2m+1}\Bigr)\Bigr] \;\ge\; 2^d,
\]
with equality $4 - 6(1-\frac{1}{2}) = 1$ at $m=1$ and $> 2\cdot 2^d$ for all $m \ge 2$ since $4(2m+1)\sin^2\frac{\pi}{4m+2} < \frac{\pi^2}{2m+1} < 2$. On $[\beta_C, \beta_Q)$, Lemma~\ref{lem:ncsos-helpers}(1) forces $d_{\SoS}(\gamma) \ge 4$. Conversely, $\beta_C - \mathcal{B}_L = \frac{1}{2}(\mathbf{A} - \mathbf{B})^\top L(\mathbf{A} - \mathbf{B}) + \frac{1}{2}P(\mathbf{A}) + \frac{1}{2}P(\mathbf{B})$, where $\frac{1}{2}(\mathbf{A}-\mathbf{B})^\top L(\mathbf{A}-\mathbf{B}) = \sum_{a=1}^{n-1}\frac{\mu_a}{2}(X_a - Y_a)^2$ contributes $n - 1$ eigenbasis squares and
\[
P(\mathbf{A}) \;:=\; \beta_C - \mathbf{A}^\top L\mathbf{A} \;\equiv\; \sum_{k=0}^{2m}\sum_{\{y,y'\}\in E(Q_d)}(A_{k,y} + A_{k,y'})^2 + 2\sum_{y\in\{0,1\}^d}\Bigl(\sum_{k=0}^{2m}(1 + A_{k,y} A_{k+1,y}) - 2\Bigr).
\]
Applying Lemma~\ref{lem:ncsos-helpers}(2) to each $C_{2m+1}$-fiber expresses $P(\mathbf{A})$ as $2^{d-1}((2d+4)m + d - 2)$ degree-$\le 2$ squares, giving $(n-1) + 2\cdot 2^{d-1}((2d+4)m + d - 2) = 2^d((2d+6)m + d - 1) - 1$ squares for $\beta_C - \mathcal{B}_L$ (plus $+1$ for $\gamma > \beta_C$), proving $d_{\SoS}(\gamma) = 4$ identically on $[\beta_C, \beta_Q)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ncsos-phases}(b)]
For $L := L(C_{2m+1} \square K_{2s+1})$ ($n = (2s+1)(2m+1)$), the eigenvalues are $(2 - 2\cos\frac{2\pi j}{2m+1}) + \nu_b$, where $\nu_b$ ranges over the spectrum of $L(K_{2s+1})$ consisting of $0$ (multiplicity~$1$) and $2s+1$ with multiplicity $2s$. Thus $\mu_0 = 0$ (multiplicity~$1$) and $\mu_{\max} = 2s + 3 + 2\cos\frac{\pi}{2m+1}$ on eigenspace $J_{\max}$ of multiplicity $4s$.

\emph{Quantum maximum $\beta_Q$ and Regime~4 ($\gamma \ge \beta_Q$):} The same eigenbasis $\NCSoS_2$ identity uses $(n-1) + 2(n - 4s) = 12sm + 6m - 2s + 2$ squares to prove $\beta_Q \le n\mu_{\max}$ and $\NCSoS = \SoS = 2$ on $\gamma \ge \beta_Q$. Setting $\theta := \frac{2\pi m}{2m+1}$ and $\phi := \frac{2\pi}{2s+1}$ (so $\sum_{a=0}^{2s} e^{i\phi a} = 0$, making $v_{(k,a)} := \cos(\theta k + \phi a)$ and $w_{(k,a)} := \sin(\theta k + \phi a)$ real $\mu_{\max}$-eigenvectors of $L$), the $1$-qubit-per-party observables $A_{(k,a)} = B_{(k,a)} := \cos(\theta k + \phi a)\sigma_X + \sin(\theta k + \phi a)\sigma_Z$ on $|\Phi^+\rangle$ achieve $\langle\mathcal{B}_L\rangle = v^\top L v + w^\top L w = n\mu_{\max} = \beta_Q$, proving $\NCSoS = \infty$ for $\gamma < \beta_Q$.

\emph{Classical maximum $\beta_C$ and Regimes~2 \& 3:} Partitioning edges into $2m+1$ cliques $K_{2s+1}$ ($\MaxCut(K_{2s+1}) = s(s+1)$) and $2s+1$ cycles $C_{2m+1}$ ($\MaxCut(C_{2m+1}) = 2m$) gives $\beta_C = 4s(s+1)(2m+1) + 8(2s+1)m$ (attained by $x_{(k,a)} = (-1)^k$ for $0 \le a \le s$ and $-(-1)^k$ for $s+1 \le a \le 2s$), with gap $\beta_Q - \beta_C = (2m+1) + (2s+1)[4 - 2(2m+1)(1 - \cos\frac{\pi}{2m+1})] \ge 2m + 2s + 2$.
\begin{itemize}
  \item \emph{Regime~2 ($\gamma \in [\beta_C, \beta_C + 2m + 1)$):} Specializing $A_{(k,a)} = B_{(k,a)} := (-1)^k x_a$ ($x \in \{\pm 1\}^{2s+1}$) fixes every cycle fiber at $8m$ and reduces $\gamma - \mathcal{B}_L$ identically to $(\gamma - \beta_C) + (2m+1)((\sum_{a=0}^{2s} x_a)^2 - 1)$. Evaluating the degree-$2s$ knapsack pseudo-expectation $\tilde{\E}_s$ of Grigoriev~\cite{Gri01b} and Laurent~\cite[Theorems~5 and~6]{Lau03} (PSD on degree $\le s$ with $\tilde{\E}_s[(\sum_{a=0}^{2s} x_a)^2] = 0$) gives $\tilde{\E}_s[\gamma - \mathcal{B}_L] = (\gamma - \beta_C) - (2m+1) < 0$, forcing $d_{\SoS}(\gamma) \ge 2s + 2$. Conversely, writing $\gamma - \mathcal{B}_L = (\gamma - \beta_C) + \frac{1}{2}(\mathbf{A}-\mathbf{B})^\top L(\mathbf{A}-\mathbf{B}) + \frac{1}{2}P(\mathbf{A}) + \frac{1}{2}P(\mathbf{B})$ with $P(\mathbf{A}) \equiv \sum_{k=0}^{2m}((\sum_{a=0}^{2s} A_{k,a})^2 - 1) + 2\sum_{a=0}^{2s}(\sum_{k=0}^{2m}(1 + A_{k,a} A_{k+1,a}) - 2)$, every cycle is $\SoS_4$ by Lemma~\ref{lem:ncsos-helpers}(2) ($4 \le 2s+2$) and every odd-clique term $(\sum_{a=0}^{2s} A_{k,a})^2 - 1$ lies in $\SoS_{2s+2}$ on $\{\pm 1\}^{2s+1}$ by Fawzi, Saunderson, and Parrilo~\cite{FSP16} (proving Laurent's Conjecture~4~\cite{Lau03} that every nonnegative quadratic form in $n$ binary variables admits a sum-of-squares certificate of degree at most $2\lceil n/2\rceil$); for instance, at $s=2$ with $e_1 := \sum_{i=1}^5 x_i$, $e_3 := \sum_{i<j<k} x_i x_j x_k$, and leave-one-out elementary symmetric polynomials $e_2^{(-i)} := \sum_{\{j,k\}\subset[5]\setminus\{i\}} x_j x_k$ and $e_3^{(-i)} := \sum_{\{j,k,\ell\}\subset[5]\setminus\{i\}} x_j x_k x_\ell$, explicitly $(\sum_{i=1}^5 x_i)^2 - 1 \equiv \frac{11}{320}\sum_{i=1}^5(2x_i + x_i e_2^{(-i)} - e_3^{(-i)})^2 + \frac{17}{320}(e_3 + 2e_1)^2 \pmod{x_i^2-1}$. Thus exact $d_{\SoS}(\gamma) = 2s + 2$.
  \item \emph{Regime~3 ($\gamma \in [\beta_C + 2m + 1, \beta_Q)$):} Lemma~\ref{lem:ncsos-helpers}(1) gives $d_{\SoS}(\gamma) \ge 4$. Conversely, at $\gamma = \beta_C + 2m + 1$, the $-1$ cancels on all $2m+1$ cliques, leaving $P_+(\mathbf{A}) \equiv \sum_{k=0}^{2m}(\sum_{a=0}^{2s} A_{k,a})^2 + 2\sum_{a=0}^{2s}(\sum_{k=0}^{2m}(1 + A_{k,a} A_{k+1,a}) - 2)$, which Lemma~\ref{lem:ncsos-helpers}(2) writes as $(4s+4)m - 2s$ squares; combined with the $n - 1$ eigenbasis squares of $\frac{1}{2}(\mathbf{A}-\mathbf{B})^\top L(\mathbf{A}-\mathbf{B})$, this gives a $((12s+10)m - 2s)$-square $\SoS_4$ certificate and exact $d_{\SoS}(\gamma) = 4$. \qedhere
\end{itemize}
\end{proof}

\section{Discussion}\label{sec:discussion}

In short, we have established four lower-bound theorems showing when algebraic, memory-limited, and semidefinite proof systems must use exponentially many written-out monomials, large working memory, or high polynomial degree: non-commutative algebraic proofs over arbitrary rings (Theorem~\ref{thm:nc-pc-ns}), full-erasure rich-gate Frege space and decision-DAG depth (Theorem~\ref{thm:frege-space}), scalar and matrix Positivstellensatz degrees (Theorem~\ref{thm:matrix-putinar}), and complete classical-versus-quantum sum-of-squares phase diagrams (Theorem~\ref{thm:ncsos-phases}).

Natural next questions stand at the boundary of each result. For free-variable non-commutative algebraic proofs, Theorem~\ref{thm:nc-pc-ns}(3) separates static full two-sided $\NCNS^{\text{2-sided}}/R$ from dynamic $\NCPC^{\mathrm{left}}/R$ in expanded monomial size across every nonzero unital ring; proving super-polynomial formula-size lower bounds for static $\NCNS^{\text{2-sided}}$ when multipliers are represented as algebraic formulas rather than expanded sums of monomials remains open. In Theorem~\ref{thm:frege-space}(a), the Peter--Weyl cylinder-norm bound depends on $d_{\max}(G)$ (or the abelian index $[G:A]$) rather than $|G|$; determining whether full-erasure space lower bounds extend to group families with no uniformly bounded abelian index and unbounded irreducible representation dimension (such as alternating groups $A_k$ as $k \to \infty$) is an inviting open direction. For matrix Positivstellensatz certificates, Theorem~\ref{thm:matrix-putinar}(b) transfers Grigoriev's Tseitin bound to $M$-fold products of any non-singleton compact spectrahedron via segment pullbacks; proving comparable linear-degree lower bounds for a single high-dimensional control or spectral-gap domain whose matrix blocks are coupled rather than independent copies remains open. Finally, while Theorem~\ref{thm:ncsos-phases} yields both a connected complete phase-diagram family with additive gap $\ge 2^d = \Theta(n/m)$ at exact degree~$4$ and a four-regime growing-$d_{\SoS}$ family, achieving a non-vanishing relative quantum--classical gap $(\beta_Q - \beta_C)/\beta_C = \Omega(1)$ paired with unboundedly growing commutative $\SoS$ degree inside a single complete phase-diagram family remains open.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author takes full responsibility for the paper.

{\raggedright}

\end{document}